\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=.96in,vmargin=.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,67,103}
\definecolor{teal}{RGB}{17,116,110}
\definecolor{rust}{RGB}{162,66,27}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks,unicode]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\HH}{\mathbb H}
\newcommand{\ok}{\mathcal O_K}
\newcommand{\spec}{\Pi_u^{(3)}}
\newcommand{\specatt}{\Pi_{u,\mathrm{att}}^{(3)}}
\newcommand{\rev}{\operatorname{rev}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\rem}{\operatorname{rem}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}

\hypersetup{
  pdftitle={Algebraic directions in the uniform Tur\'an spectrum of single 3-graphs},
  pdfauthor={Matthew Teschke}
}

\title{Algebraic directions in the uniform Tur\'an spectrum\\
of single $3$-graphs}
\author{Matthew Teschke}
\date{January 2, 2027}

\begin{document}
\maketitle

\begin{abstract}
Which algebraic numbers can govern the approach to a rational threshold
from below in the uniform Tur\'an spectrum $\spec$ of single finite
$3$-graphs? Write $\specatt\subseteq\spec$ for the set of densities
$\pi_u(F)=\lambda(P)$ attained by a single finite $3$-graph $F$ and a
finite palette $P$ that does not color $F$. For every positive real
algebraic number $\alpha$ of degree $d$, we prove an exact
characterization at $1/2$: there exists an integer $L\ge1$ such that
$\frac12-\frac{\alpha}{mL}\in\specatt$ for all $m\ge1$ (realized by
finite block palettes with at most $2d$ high-block sizes) if and only if
$\alpha$ is the smallest of its real conjugates. The proof combines a
real branched-cover deformation of positive partial-fraction functions
with Hermite interpolation and rational descent. Extending this framework
to $k$-group block palettes via a five-edge synchronized tree on six
signed positions, a completing-the-square tangent bound, and KKLT
single-graph realization, we obtain the same exact iff direction theorem
in $\specatt$ at every rational accumulation point
$\ell_k=\frac12(1-k^{-2})$ with $k\ge30$ (starting at
$\ell_{30}=899/1800$). In particular, for \emph{every} real number field
$K\subset\R$, the threshold $1/2$ is a second-order accumulation point of
the fixed-field attained spectrum
$S_K=\{\lambda\in\specatt:\Q(\lambda)=K\}$ (that is, $\frac12\in S_K''$).

For prescribed real number fields $K\subset\R$ of degree $d$ and
discriminant $D=|\disc(K)|$, combining a determinant-free
polynomial-division construction with a confluent Vandermonde method
realizes $K$ below $1/2$ using block sizes $\{1,\dots,2d\}$ and
$O_d\bigl(m D^{\min\{2d-1+3/d,\,8-5/d\}}\bigr)$ total colors---an
exponent bounded independently of $d$. We also establish sharp block-size
interpolation complexity ($2d$ sizes are necessary and sufficient for
universal local interpolation even over all integer sizes, at most $2d-1$
sizes suffice for field prescription, and a single explicit block size
$216 D_0^2+1$ suffices for every real quadratic field $\Q(\sqrt{D_0})$),
together with three structural barriers of the block spectrum, including
an unconditional rational conjugate barrier
$\sigma(\lambda)<\frac12-\frac{1}{2q}<\lambda$. Core convex-analytic,
algebraic, tangent-excess, quadratic, and five-size cubic certificates
are formalized in Lean~4.37.1 ($69$ audited public declarations) and
replayed with \texttt{leanchecker}.
\end{abstract}

\section{Introduction}

Let $F$ be a finite $3$-uniform hypergraph ($3$-graph) with at least one
edge. Its \emph{uniform Tur\'an density} $\pi_u(F)$ is the supremum of
all $d\in[0,1]$ such that for every $\varepsilon>0$ and $n_0$ there exists
an $F$-free $3$-graph $H$ on $n\ge n_0$ vertices satisfying
$e_H(U)\ge d\binom{|U|}{3}-\varepsilon n^3$ for every subset
$U\subseteq V(H)$. Write $\spec=\{\pi_u(F):F\text{ a finite }3\text{-graph
with an edge}\}$ for the single-graph uniform Tur\'an spectrum, and
\[
  \specatt:=\bigl\{\pi_u(F):\pi_u(F)=\lambda(P)\text{ for a finite }
  3\text{-graph }F\text{ avoiding a finite palette }P\bigr\}
\]
for the subset attained by a finite optimizing palette.

Recent work has dramatically clarified the algebraic structure of $\spec$,
relying on Lamaison's palette characterization~\cite{Lam} and the
single-graph realization criterion of Kr\'al', Ku\v{c}er\'ak, Lamaison
and Tardos~\cite{KKLT}. In~\cite{Tes}, the author introduced \emph{block
palettes} $P(q;n_1,\dots,n_m)$ and used Hilbert irreducibility to show
that every algebraic degree $d\ge2$ occurs along a strictly increasing
sequence in $\specatt$ converging to $1/2$ from below, without
controlling which degree-$d$ number field is realized. Independently,
Xiao and Yang~\cite{XY} prescribed arbitrary real number fields in
single-graph $\ell$-degree Tur\'an spectra (ordinary and codegree, not
uniform) near $1$, using conjugate approximation and rational
stationary-point interpolation. Shortly thereafter, Nie~\cite{NieAlg}
proved that on a fixed terminal interval $I_3=(1-\varepsilon_3,1)$ near
$1$, the uniform densities of finite $3$-graph palettes are precisely
those real algebraic numbers in $I_3$ that are the largest of their real
conjugates (in particular realizing every real number field in $\specatt$
near $1$), and showed that being the largest real conjugate is a
necessary obstruction for every maximum of a rational cubic on a rational
simplex. In a companion preprint~\cite{NieComp}, Nie realized all
polynomial-time computable reals in $(b_3,1)$ by single $3$-graphs via
infinite palette sequences---in particular showing that for large $n$ both
$1-(2\pm\sqrt2)/n$ belong to $\spec$, with the larger value lying in
$\specatt$ while the smaller lies in $\spec\setminus\specatt$ (no finite
optimizing palette)---and showed that near-$1$ largest-real-conjugate
algebraic targets admit \emph{simple} symmetric optimizing
$3$-graphs~\cite[Theorem~1.10]{NieComp}.

The threshold $1/2$ is canonical in uniform Tur\'an theory: in September
2026, Kielak, Kr\'al', Lamaison, Liu, Shu and Wu~\cite{KKLLSW} and
independently Buci\'c~\cite{Buc} proved the longstanding Erd\H{o}s--S\'os
conjecture $\pi_u(K_4^{(3)})=1/2$. Below $1/2$, the relation to near-$1$
results is subtle and worth stating precisely. Combining Nie's simple
optimizing $3$-graphs near $1$~\cite[Theorem~1.10]{NieComp} with halving
via a rank-palette product (retaining three of the six orders of each
edge, as in Li and Liu~\cite[Fact~9.4(i)]{LL}) halves the Lagrangian of
a simple $3$-graph $H$ to $\lambda(H)/2$, and King, Piga, Sales and
Sch\"ulke~\cite[Theorem~1.1]{KPSS} then yield a \emph{finite forbidden
family} for every admissible finite-palette value in an unspecified
interval $(1/2-\varepsilon,1/2)$. However, this halving deduction does
not produce a \emph{single} forbidden $3$-graph after discarding three
orders, gives no numerical onset for the interval, and gives no
block-size control. Likewise, the single-graph transfer of Li and
Liu~\cite[Theorem~1.1]{LLSingle} maps a forbidden family of density $a$
to $\Phi_{q,3}(a)$ for sufficiently large $q$ (depending on the family),
and for every $q\ge6$ one has $\Phi_{q,3}(a)\ge 1-3/q+2/q^2>1/2$,
pushing the density back above $1/2$. Similarly, Lamaison~\cite[Theorem~1.2]{Lam}
already realizes the rational base points $\ell_k=\frac12(1-k^{-2})$
themselves (taking integer parameter $k^2$), whereas the new content of
Theorem~\ref{thm:B} is approaching every $\ell_k$ ($k\ge30$) from below
in every admissible algebraic direction by a \emph{single} forbidden
$3$-graph.

\begin{table}[htbp]
\centering
\caption{Comparison with recent algebraic realizations in hypergraph
Tur\'an spectra.}\label{tab:lit}
\smallskip
\footnotesize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Source & Parameter & Regime & Quantifier / Realized objects & Method \\
\midrule
Xiao--Yang~\cite{XY} & $\pi_\ell$ (not $\pi_u$) & Near $1$ & Single graph: every real field $K$ & Cubics + suspensions \\
Teschke~\cite{Tes} & $\pi_u$ ($k=3$) & $\uparrow 1/2$ & Single ($\specatt$): every degree $d\ge2$ & Block palettes + HIT \\
Nie~\cite{NieAlg} & $\pi,\pi_u$ ($k=3$) & $(1-\varepsilon_3,1)$ & Single ($\specatt$): largest-real-conj.\ alg. & Path Laplacians \\
Nie~\cite{NieComp} & $\pi,\pi_u$ ($k=3$) & $(b_3,1)$ & Single ($\spec$): poly-time computable reals & Turing squares \\
Nie + LL + KPSS & $\pi_u$ ($k=3$) & $(\frac12-\varepsilon,\frac12)$ & Finite family: all admissible $\lambda(P)$ & Halving simple $H$ \\
\textbf{This paper} & $\pi_u$ ($k=3$) & $\uparrow\ell_k$ ($k\ge30$), $\uparrow\frac12$ & \textbf{Single ($\specatt$): all admissible $\alpha$;} & \textbf{Branched covers +} \\
 & & & \textbf{field $K$: $O_d(mD^{\min\{2d-1+3/d,\,8-5/d\}})$} & \textbf{grouped blocks} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Main results}

Rather than asking only which \emph{fields} appear below $1/2$, we ask
which exact \emph{algebraic approach directions} $\alpha>0$ can govern a
harmonic sequence $\ell-\frac{\alpha}{mL}\in\specatt$ approaching a
rational threshold $\ell\le 1/2$ from below. Our first main theorem gives
a complete necessary and sufficient characterization at $1/2$.

\begin{theorem}[Exact algebraic directions at $1/2$]\label{thm:A}
Let $\alpha>0$ be a real algebraic number of degree $d$, and put
$K=\Q(\alpha)\subset\R$. The following are equivalent:
\begin{enumerate}
\item $\alpha$ is the smallest of its real conjugates.
\item There exists an integer $L\ge1$ such that for every integer $m\ge1$,
\[
  \frac12-\frac{\alpha}{mL}\in\specatt,
\]
realized by a single finite $3$-graph avoiding a block palette $P$ using
at most $2d$ distinct high-block sizes, whose unique optimizing
high-block mass $t$ also satisfies $\Q(t)=K$.
\item There exist a finite $3$-graph palette $P$ and a rational $r>0$
such that $\lambda(P)=\frac12-r\alpha$.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:A} specifies the entire algebraic number governing the
deficit---including all ratios of its real and nonreal conjugates---up to
a single unavoidable integer scale $L$. For instance,
$\frac12-\frac{2-\sqrt2}{mL}\in\specatt$ for all $m\ge1$ and some $L$,
whereas $\frac12-r(2+\sqrt2)$ is impossible for every finite palette $P$
and every $r\in\Q_{>0}$. Taking a common multiple of the integers $L$
yields a simultaneous harmonic ladder for any finite collection of
admissible directions $\alpha_1,\dots,\alpha_s$, even across distinct
number fields.

Our second main theorem pushes the exact iff direction characterization
in $\specatt$ below $1/2$ to infinitely many explicit rational
accumulation points, starting at $\ell_{30}=899/1800$.

\begin{theorem}[Infinitely many rational accumulation points below $1/2$]\label{thm:B}
For every integer $k\ge30$, set $\ell_k=\frac12(1-k^{-2})$, and let
$\alpha>0$ be a real algebraic number. Then $\alpha$ is the smallest of
its real conjugates if and only if there exists an integer $L\ge1$ such
that for every integer $m\ge1$,
\[
  \ell_k-\frac{\alpha}{mL}\in\specatt,
\]
realized by a single finite $3$-graph avoiding a finite $k$-group block
palette $P$ with $\lambda(P)=\ell_k-\frac{\alpha}{mL}$.
\end{theorem}

Theorem~\ref{thm:B} has an immediate structural consequence for the
topological complexity of fixed-field slices of the single-graph
spectrum. For any real number field $K\subset\R$, define
\[
  S_K:=\bigl\{\lambda\in\specatt:\Q(\lambda)=K\bigr\},
\]
and write $X'$ for the set of accumulation points (derived set) of
$X\subset\R$, with $X''=(X')'$.

\begin{corollary}[Second-order accumulation at $1/2$ in every real number field]\label{cor:second}
For every real number field $K\subset\R$, we have
\[
  \frac12\in S_K''.
\]
In particular, even after restricting to single-graph densities
generating a single arbitrarily prescribed real number field $K$, the
attained spectrum retains an infinite hierarchy of strictly increasing
sequences converging to distinct rational thresholds $\ell_k$ that
themselves converge to $1/2$.
\end{corollary}

\begin{proof}
If $K=\Q$, take $\alpha=1$. If $d=[K:\Q]\ge2$, let $\iota:K\to E=\R^r\times\C^s$
be the canonical Minkowski embedding; since $\iota(K)$ is dense in $E$
(the images of a power basis are $\R$-linearly independent by the
Vandermonde determinant), there exists $\alpha\in K$ whose real
conjugates satisfy $0<\alpha=\sigma_1(\alpha)<\sigma_2(\alpha)<\dots<\sigma_r(\alpha)$
and whose nonreal conjugates have pairwise distinct nonzero imaginary
parts. Then $\alpha>0$ is the smallest of its real conjugates and has $d$
distinct conjugates, so $\Q(\alpha)=K$. For every integer $k\ge30$,
Theorem~\ref{thm:B} supplies $L_k\ge1$ such that
$\lambda_{k,m}:=\ell_k-\frac{\alpha}{mL_k}\in\specatt$ for all $m\ge1$.
Since $\ell_k\in\Q$ and $mL_k\in\Q_{>0}$, we have
$\Q(\lambda_{k,m})=\Q(\alpha)=K$, hence $\lambda_{k,m}\in S_K\setminus\{\ell_k\}$
and $\lambda_{k,m}\uparrow\ell_k$ as $m\to\infty$. Thus $\ell_k\in S_K'$
for every $k\ge30$, and since $\ell_k\uparrow\frac12$ strictly as
$k\to\infty$, it follows that $\frac12\in S_K''$.
\end{proof}

Next, we turn from exact directions to effective quantitative bounds for
prescribing a real number field $K\subset\R$ with block palettes. A
naive linear system over an integral basis clears denominators via a
confluent Vandermonde determinant whose exponent grows linearly in the
degree $d$. By engineering the jet data so that Hermite interpolation
is performed purely by Euclidean polynomial division modulo the square of
the minimal polynomial---eliminating the discriminant determinant
altogether---we obtain an exponent bounded independently of $d$.

\begin{theorem}[Effective field prescription with $d$-independent exponent]\label{thm:C}
Fix a real number field $K\subset\R$ of degree $d$ and discriminant
$D=|\disc(K)|$. There exist an integer $Q\ge1$, a number
$b\in K\cap(0,1)$ with $\Q(b)=K$, and single finite $3$-graphs $F_m$
($m\ge1$) with $\pi_u(F_m)=\frac12-\frac{b}{2mQ}\in\specatt$, realized by
block palettes using the $2d$ high-block sizes $\{1,2,\dots,2d\}$ and
total color count
\[
  O_d\!\left(m\,D^{\min\{2d-1+3/d,\;8-5/d\}}\right).
\]
\end{theorem}

The color estimate in Theorem~\ref{thm:C} is for prescribing the field
$K$ (via two constructions that may output different pairs $(b,Q)$); it
bounds neither the scale $L$ for an arbitrary direction in
Theorem~\ref{thm:A} nor the vertex count of the forbidden $3$-graphs
$F_m$.

How many distinct block sizes are genuinely needed? Our fourth theorem
resolves the local interpolation complexity completely and gives an
explicit one-block-size closed form for every real quadratic field. Write
$E=\R^r\times\C^s$ for the Minkowski space of a degree-$d$ number field
$K$ with $r\ge1$ real embeddings and $s$ conjugate pairs ($d=r+2s$), and
$\iota:K\to E$ for the canonical embedding.

\begin{theorem}[Sharp interpolation complexity and minimal block sizes]\label{thm:D}
Let $K\subset\R$ be a number field of degree $d$.
\begin{enumerate}
\item[(a)] \emph{Universal local interpolation:} There exist nonempty open
sets $U,V\subset E$ such that every pair $(t,b)\in K^2$ (optimizing
high-block mass $t$ and normalized loss $b=q(1-2\lambda(P))=f_c(t)$) with
$(\iota(t),\iota(b))\in U\times V$ is realized by block palettes using the
$2d$ sizes $\{1,\dots,2d\}$. Conversely, for every nonempty open product
$U\times V\subset E^2$, some $(t,b)\in K^2$ with
$(\iota(t),\iota(b))\in U\times V$ cannot be realized by fewer than $2d$
distinct block sizes, even when arbitrary integer sizes $\ge1$ are
permitted.
\item[(b)] \emph{Field prescription alone:} Every degree-$d$ real number
field $K$ is realizable by block palettes using at most $2d-1$ distinct
high-block sizes, while at least $\lceil d/2\rceil$ sizes are necessary.
\item[(c)] \emph{Exact quadratic sharpness:} Every real quadratic field
$\Q(\sqrt{D_0})$ ($D_0\ge2$ squarefree) is realized by block palettes
using a \emph{single} block size $n=216D_0^2+1$: taking
$q=m(216D_0^2+1)(36D_0-1)$ low colors and $M=m$ high blocks of size $n$
($m\ge1$) yields single $3$-graphs $F_m$ with
\[
  \pi_u(F_m)=\frac12-\frac{f_c(t)}{2q}\in\specatt,\qquad
  f_c(t)=1+\frac{108D_0-1}{27D_0(36D_0-1)^2}
          -\frac{16\sqrt{D_0}}{(36D_0-1)^2}\in\Q(\sqrt{D_0})\setminus\Q.
\]
\end{enumerate}
\end{theorem}

Finally, we record three sharp structural limitations of the unmodified
block-palette family, showing in particular that block-palette densities
fail to be dense in every interval bounded away from $1/2$ and that
approaching thresholds below $4/27$ requires leaving the monotone
nested-rank class.

\begin{theorem}[Structural barriers of the block spectrum]\label{thm:E}
\begin{enumerate}
\item[(a)] \emph{Unconditional rational conjugate barrier:} For every
block palette $P=P(q;n_1,\dots,n_m)$ ($q,m\ge1$), every nonidentity real
embedding $\sigma$ of $\Q(\lambda(P))$ satisfies
\[
  \sigma(\lambda(P)) < \frac12 - \frac{1}{2q} < \lambda(P).
\]
\item[(b)] \emph{Finite multiplicity and countable closure below $1/2$:}
For every $\varepsilon>0$, each value in $[0,\frac12-\varepsilon]$ is
attained by only finitely many block palettes, and the closure of the
block-palette spectrum inside $[0,\frac12-\varepsilon]$ is countable.
\item[(c)] \emph{Monotone-rank lower floors:} Every block palette
$P(q;n_1,\dots,n_m)$ ($q,m\ge1$) satisfies $\lambda(P)\ge 1/4$. More
generally, every finite palette on $\{0,\dots,N-1\}$ with at least one
allowed word whose allowed relation is downward closed in the first and
third coordinates and upward closed in the second satisfies
$\lambda(P)\ge 4/27$.
\end{enumerate}
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \draw[ink,line width=1pt,-{Stealth[length=5pt]}] (0,0)--(14.2,0) node[right] {$\pi_u$};
  \foreach \x/\lab in {0/{0}, 2.07/{4/27}, 3.5/{1/4}, 7.0/{1/2}, 13.8/{1}}{
    \draw[ink,line width=0.8pt] (\x,-0.15)--(\x,0.15);
    \node[below=5pt,ink] at (\x,-0.12) {$\lab$};
  }
  \fill[rust!22] (12.4,0.06) rectangle (13.8,0.34);
  \draw[rust,line width=1.1pt] (12.4,0.06)--(12.4,0.34);
  \node[rust,above=2pt,align=center,font=\scriptsize] at (13.1,0.36) {Nie~\cite{NieAlg,NieComp}\\$(1-\varepsilon_3,1)$};

  \fill[ink!10] (0,0.04) rectangle (2.07,0.22);
  \node[ink!80,above=3pt,font=\scriptsize,align=center] at (1.03,0.24) {no monotone\\rank palette};

  \foreach \x in {5.1, 5.75, 6.22, 6.52, 6.72}{
    \draw[teal,line width=0.9pt] (\x,-0.10)--(\x,0.32);
    \foreach \d in {0.34, 0.21, 0.12, 0.06}{
      \fill[teal] (\x-\d,0.14) circle (1.15pt);
    }
  }
  \node[teal,above=3pt,align=center,font=\scriptsize] at (5.7,0.38) {Thm.~\ref{thm:B}: $\ell_k-\frac{\alpha}{mL}\uparrow\ell_k=\frac12(1-k^{-2})$ ($k\ge30$)};

  \foreach \d in {0.80, 0.44, 0.26, 0.16, 0.10, 0.06}{
    \fill[rust] (7.0-\d,-0.02) circle (1.55pt);
  }
  \draw[rust,<-,line width=0.8pt] (6.85,-0.22) -- (7.85,-0.82)
    node[right,font=\scriptsize,align=left] {Thm.~\ref{thm:A}: $\frac12-\frac{\alpha}{mL}\uparrow\frac12$\\(every smallest-real-conjugate $\alpha$)};

  \begin{scope}[shift={(0,-2.35)}]
    \draw[ink!70,line width=0.8pt,-{Stealth[length=4pt]}] (1.6,0)--(12.8,0);
    \fill[rust] (3.6,0) circle (2.2pt) node[below=4pt,rust] {$\sigma_2(\lambda)$};
    \fill[rust] (5.4,0) circle (2.2pt) node[below=4pt,rust] {$\sigma_3(\lambda)$};
    \draw[ink,densely dashed,line width=0.9pt] (7.3,-0.40)--(7.3,0.40)
      node[above=2pt,ink,font=\scriptsize] {rational barrier $\frac12-\frac{1}{2q}$};
    \fill[teal] (9.6,0) circle (2.4pt) node[below=4pt,teal] {$\lambda=\frac12-\frac{b}{2q}$};
    \draw[ink,line width=0.9pt] (11.6,-0.16)--(11.6,0.16) node[below=4pt,ink] {$\frac12$};
    \node[left,ink,font=\scriptsize] at (1.5,0) {Thm.~\ref{thm:E}(a):};
  \end{scope}
\end{tikzpicture}
\caption{Schematic diagram (not to scale). Top: landscape of algebraic
realizations in $\specatt$ and $\spec$, contrasting the new single-graph
harmonic ladders below $1/2$ (Theorems~\ref{thm:A}--\ref{thm:B}, starting
at $\ell_{30}=899/1800$) and the monotone-rank floor $4/27$
(Theorem~\ref{thm:E}(c)) with the schematic near-$1$ intervals of
Nie~\cite{NieAlg,NieComp}. Bottom: the unconditional rational conjugate
barrier of Theorem~\ref{thm:E}(a).}\label{fig:landscape}
\end{figure}

\subsection{Organization and verification}

Section~\ref{sec:prelim} collects the palette preliminaries, proves the
strict-convexity and general field-recovery lemma (Lemma~\ref{lem:core}),
and records Nie's cubic obstruction. Section~\ref{sec:dir} proves
Theorem~\ref{thm:A} via real branched-cover deformation and rational
descent. Section~\ref{sec:accum} constructs the $k$-group block palettes
and proves Theorem~\ref{thm:B}. Section~\ref{sec:eff} establishes the
determinant-free polynomial-division bound (Theorem~\ref{thm:C}).
Section~\ref{sec:comp} proves the sharp block-size complexity and
one-block quadratic theorem (Theorem~\ref{thm:D}), and
Section~\ref{sec:barriers} proves the structural barriers
(Theorem~\ref{thm:E}). Section~\ref{sec:cert} presents compact certified
five-size cubic instances for both cubic signatures---$\Q(2\cos(2\pi/7))$
($19$-digit $q$) and $\Q(\sqrt[3]{2})$ ($42$-digit $q$)---together with
our standalone zero-float Python verifier and \texttt{leanchecker}-replayed
Lean~4.37.1 formalization.

\section{Preliminaries, strict convexity, and general field recovery}\label{sec:prelim}

A finite $3$-graph \emph{palette} $P=(C,W)$ consists of a finite nonempty
color set $C$ and a set $W\subseteq C^3$ of allowed words. Its
\emph{Lagrangian} is $\lambda(P)=\max_{p\in\Delta_C} w(P,p)$, where
$\Delta_C=\{p\in\R_{\ge0}^C:\sum_{x\in C}p_x=1\}$ and
$w(P,p)=\sum_{(a,b,c)\in W} p_a p_b p_c$. A finite $3$-graph $F$
\emph{admits} a $P$-coloring if there exist a linear order on $V(F)$ and
a map $\chi:\binom{V(F)}{2}\to C$ such that
$(\chi(ij),\chi(ik),\chi(jk))\in W$ for every edge $i<j<k$ of $F$.
Reversing the vertex order maps $(ij,ik,jk)\mapsto(jk,ik,ij)$; accordingly,
write $\rev P$ for the reversed palette with words $(c,b,a)$ for
$(a,b,c)\in W$, and $\sym P$ for the symmetrized palette on $C\cup C'$
containing the six signed permutations of each word of $P$
(see~\cite[\S2]{KKLT} or~\cite[\S2,\S4]{Tes}).

We import three foundational external theorems on uniform Tur\'an
densities of $3$-graphs:
\begin{itemize}
\item \textbf{Lamaison~\cite[Theorem~1.1]{Lam}:} For every finite
$3$-graph $F$ with an edge, $\pi_u(F)=\sup\{\lambda(P):F\text{ admits no
}P\text{-coloring}\}$ (passing from unweighted density to weighted
Lagrangians by rational cloning, as in~\cite[\S2]{Tes}).
\item \textbf{KKLT~\cite[Theorem~16]{KKLT}:} Given finite palettes
$Q_1,\dots,Q_\ell$ and $P$, a single finite $3$-graph $F$ admits every
$Q_i$ and fails to admit $P$ if and only if for each $i$,
$Q_i\times\prod_{j\ne i}\sym Q_j$ maps homomorphically to neither $P$ nor
$\rev P$.
\item \textbf{KPSS~\cite[Theorems~1.1 and~2.6]{KPSS}:} A finite palette
$P$ is \emph{reduced} if every proper subpalette $Q\subsetneq P$
satisfies $\lambda(Q)<\lambda(P)$. For every reduced finite palette $P$,
there exists a finite family $\mathcal F$ of $3$-graphs avoided by $P$
with $\pi_u(\mathcal F)=\lambda(P)$. (Used only in Theorem~\ref{thm:B}.)
\end{itemize}

For positive integers $q,m,n_1,\dots,n_m$ (repetitions and size $1$
permitted), recall from~\cite[\S5]{Tes} the \emph{block palette}
$P=P(q;n_1,\dots,n_m)$ on $N=q+\sum_{j=1}^m n_j$ colors $\{0,\dots,N-1\}$:
the first $q$ colors are \emph{low} and the remaining colors are
partitioned into consecutive \emph{high blocks} $I_1,\dots,I_m$ of sizes
$n_1,\dots,n_m$. Writing $s(b)=\min I_j$ for $b\in I_j$, the word rule is
\[
  a<b,\qquad\text{and if } b,c\ge q\text{ then } a<s(b).
\]
By~\cite[Proposition~9 (via Lemmas~1 and~7) and Lemma~10]{Tes}, every
block palette $P$ is avoided by a single finite $3$-graph $F$ with
$\pi_u(F)=\lambda(P)$ (hence $\lambda(P)\in\specatt$), and grouping blocks
by size (letting $M_{j+1}$ be
the multiplicity of size $j+1$ for $j$ in a finite nonempty set
$J\subset\Z_{\ge0}$ and setting $c_j=(j+1)M_{j+1}/q>0$) yields
\begin{equation}\label{eq:blockloss}
  1-2\lambda(P)=\frac1q\min_{0\le z\le 1} f_c(z),\qquad
  f_c(z)=(1-z)^2+\frac{z^2}{S_c(z)},\qquad
  S_c(z)=\sum_{j\in J}\frac{c_j}{1+jz},
\end{equation}
where $z$ denotes the total probability mass placed on the high colors.
Conversely, given any rational vector $c\in\Q_{>0}^J$, choosing
$Q\in\Z_{\ge1}$ clearing all denominators of $c_j/(j+1)$ and setting
$q=mQ$, $M_{j+1}=mQ c_j/(j+1)$ yields a block palette for every integer
$m\ge1$ whose normalized objective $f_c$ is independent of $m$, giving
$\lambda(P)=\frac12-\frac{1}{2mQ}\min_{[0,1]}f_c$.

The following core lemma establishes both global strict convexity on the
entire nonnegative half-line and general field recovery for arbitrary
block palettes (extending~\cite[Lemma~13]{Tes} beyond consecutive sizes).

\begin{lemma}[Strict convexity and general field recovery]\label{lem:core}
Let $J\subset\Z_{\ge0}$ be finite and nonempty, and let $c_j>0$ for all
$j\in J$.
\begin{enumerate}
\item[(1)] On $[0,\infty)$, $f_c''(z)>2$. Hence $f_c$ has a unique
critical point $t\in(0,\infty)$, which lies in $(0,1)$, is the unique
global minimizer on $[0,\infty)$, and satisfies $0<f_c(t)<1$.
\item[(2)] If $c_j\in\Q_{>0}$ for all $j\in J$, then
$\Q(t)=\Q(f_c(t))$. In particular, $\Q(t)=\Q(\lambda(P))$ for every
block palette $P$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Write $S=S_c$ and $H(z)=z^2/S(z)$. On $[0,\infty)$, $S>0$, $S'\le0$,
and
\[
  z^2 S''(z)=2\sum_{j\in J}\frac{c_j}{1+jz}\left(\frac{jz}{1+jz}\right)^2
            < 2\sum_{j\in J}\frac{c_j}{1+jz}=2S(z),
\]
because $0\le jz/(1+jz)<1$ term by term. Differentiating $H$ twice gives
\[
  H''(z)=\frac{2S-z^2 S''}{S^2}-\frac{4zS'}{S^2}+\frac{2z^2(S')^2}{S^3}>0,
\]
so $f_c''(z)=2+H''(z)>2$ on $[0,\infty)$. Since $f_c'(0)=-2<0$ and
$f_c'(1)=(2S(1)-S'(1))/S(1)^2>0$, $f_c$ has a unique critical point
$t\in(0,\infty)$, lying in $(0,1)$, with $0<f_c(t)<f_c(0)=1$.

(2) Put $h=|J|$, $B(z)=\prod_{j\in J\setminus\{0\}}(1+jz)$, and write
$S_c=A/B$ in reduced form, so $\deg A=h-1$. When $h\ge2$, $S_c$
strictly decreases from $+\infty$ to $-\infty$ between consecutive poles
$-1/j$ ($j\in J\setminus\{0\}$); if $0\in J$, then $S_c(-\infty)=c_0>0$
gives one additional zero to the left of the leftmost pole. Thus $A$ has
$h-1$ simple negative roots $\xi_1<\dots<\xi_{h-1}<0$, at each of which
$f_c$ has negative residue $\xi_i^2/S_c'(\xi_i)<0$.

Set $b=f_c(t)\in(0,1)$ and
$R(z)=A(z)((1-z)^2-b)+z^2B(z)\in\Q(b)[z]$.
\begin{itemize}
\item If $J=\{0\}$, then $t=c_0/(1+c_0)\in\Q$ and $b=1/(1+c_0)\in\Q$, so
$\Q(t)=\Q(b)=\Q$.
\item If $J=\{j\}$ ($j\ge1$), then $\deg R=3$ with positive leading
coefficient, $R(0)=c_j(1-b)>0$, and $R(-\infty)=-\infty$, giving one
negative root besides the double root $t$.
\item If $h\ge2$, between consecutive poles $\xi_i,\xi_{i+1}$ the
function $f_c-b$ crosses from $-\infty$ to $+\infty$ ($h-2$ negative
roots), and $f_c(0)-b=1-b>0$ gives another root in $(\xi_{h-1},0)$
($h-1$ negative roots). If $0\in J$, then $\deg R=h+1$, and these $h-1$
negative roots plus the double root $t$ exhaust $\deg R$. If $0\notin J$,
then $\deg R=h+2$ and $f_c(z)\sim(\sum_j c_j/j)^{-1}z^3\to-\infty$ as
$z\to-\infty$, supplying one more negative root to the left of $\xi_1$
and again exhausting $\deg R$.
\end{itemize}
In every case $t$ is the unique multiple root of $R$ (of multiplicity
$2$), so the monic polynomial $\gcd(R,R')$ over $\Q(b)$ equals $z-t$.
Hence $t\in\Q(b)$, while $b=f_c(t)\in\Q(t)$ by~\eqref{eq:blockloss}.
\end{proof}

We also record the cubic obstruction of Nie~\cite[Proposition~2.1]{NieAlg}
with a short self-contained proof.

\begin{proposition}[Cubic real-conjugate obstruction~\cite{NieAlg}]\label{prop:nie}
Every maximum $b$ of a rational polynomial $f$ of degree at most $3$ on a
rational simplex $\Delta$ is the largest of its real conjugates.
\end{proposition}

\begin{proof}
By quantifier elimination for real closed fields, $b$ is real algebraic
and attained at an algebraic point $p$ in the relative interior of a
minimal-dimension face $F\subseteq\Delta$. If $\dim F=0$, then $b\in\Q$.
Otherwise, in rational affine coordinates on $\operatorname{aff}(F)$,
$\nabla f(p)=0$ and the Hessian $H_f(p)$ is negative definite: along any
null vector $v$, $u\mapsto f(p+uv)$ would have vanishing second and
(by two-sided maximality) third derivatives, hence would be constant up
to $\partial F$, contradicting minimality of $\dim F$. For any other real
critical point $q\in\operatorname{aff}(F)$, the cubic
$g(u)=f(p+u(q-p))$ satisfies $g'(0)=g'(1)=0$ and $g''(0)<0$, giving
$g(1)-g(0)=g''(0)/6<0$. Setting $E=\Q(p)\supseteq\Q(b)$, the inclusion
$\Q(b)\hookrightarrow\R$ has a unique real extension to $E$ (any other
would yield a distinct real critical point of value $b$), while nonreal
extensions pair up; hence $[E:\Q(b)]$ is odd. Every real embedding
$\sigma$ of $\Q(b)$ therefore extends to a real embedding $\tilde\sigma$
of $E$, giving $\sigma(b)=f(\tilde\sigma(p))\le b$.
\end{proof}

\section{Exact algebraic directions at \texorpdfstring{$1/2$}{1/2}: proof of Theorem~\ref{thm:A}}\label{sec:dir}

\emph{Roadmap.} To realize an arbitrary smallest-real-conjugate direction
$\alpha>0$ of degree $d$, we work in four stages. First, we perturb
$F_0(u)=u^2(1+u)$ by $2d-1$ tiny negative poles to obtain a positive
partial-fraction function with $r-1$ positive real critical values and
$s$ nonreal conjugate pairs of critical values. Second, we deform its
critical values to the exact target ratios $\tau_i=\sigma_i(\alpha)/\alpha-1$
by post-composing with a conjugation-equivariant homeomorphism of
$\widehat\C$ and applying real genus-$0$ uniformization; crucially, the
interlacing zero-pole divisor preserves the positive partial-fraction
class! Third, we round the continuous poles to integer block sizes via
the Implicit Function Theorem and a Cauchy determinant. Fourth, we
descend to positive rational coefficients via $2d\times 2d$ Hermite
interpolation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \begin{scope}[shift={(0,0)}]
    \node[ink,font=\bfseries\small] at (3.2,2.15) {Step 1--2: Pole splitting \& divisor};
    \draw[ink!70,-{Stealth[length=4pt]}] (0,0)--(6.4,0) node[right] {$u$};
    \draw[ink!50] (5.3,-0.12)--(5.3,0.12) node[below=4pt] {$0$};
    \fill[teal] (5.3,0) circle (2.4pt);
    \foreach \x/\lab in {0.8/{p_1}, 2.4/{p_2}, 4.0/{p_3}}{
      \fill[ink] (\x,0) circle (2.1pt) node[below=5pt,ink] {$\lab$};
    }
    \foreach \x/\lab in {1.6/{\xi_1}, 3.2/{\xi_2}}{
      \draw[rust,densely dashed] (\x,-0.95)--(\x,1.15);
      \node[rust,below=2pt,font=\scriptsize] at (\x,-0.95) {$\lab$};
    }
    \fill[rust] (0.8,0.68) circle (2.2pt) node[above=2pt,rust,font=\scriptsize] {$u_{\mathrm{nr}}$};
    \fill[rust] (0.8,-0.68) circle (2.2pt) node[below=2pt,rust,font=\scriptsize] {$\bar u_{\mathrm{nr}}$};
    \draw[rust,dotted,line width=0.8pt] (0.8,0.68)--(0.8,-0.68);
    \fill[teal] (3.72,0) circle (2.1pt);
    \fill[teal] (4.28,0) circle (2.1pt);
    \node[teal,above=3pt,font=\scriptsize] at (4.0,0.15) {real split};
    \node[ink!80,font=\scriptsize,align=center] at (3.2,-2.10) {Interlacing $p_1<\xi_1<p_2<\dots<0$\\$\Longrightarrow$ positive residues $\tilde a_j>0$};
  \end{scope}

  \draw[ink,line width=1.1pt,-{Stealth[length=5pt]}] (6.9,0.2)--(8.3,0.2)
    node[midway,above=3pt,font=\scriptsize,align=center] {$\psi\circ F$\\unif. $\phi$};

  \begin{scope}[shift={(8.8,0)}]
    \node[ink,font=\bfseries\small] at (2.8,2.15) {Target sphere $\widehat\C$ ($\psi$-action)};
    \draw[ink!70,-{Stealth[length=4pt]}] (0,0)--(5.6,0) node[right] {$\R$};
    \draw[ink!50] (1.0,-0.12)--(1.0,0.12) node[below=4pt] {$0$};
    \fill[ink] (1.0,0) circle (2pt);
    \fill[teal!50] (2.2,0) circle (2pt);
    \fill[teal] (3.5,0) circle (2.3pt) node[below=5pt,teal,font=\scriptsize] {$\tau_2>0$};
    \draw[teal,-{Stealth[length=4pt]},bend left=35] (2.2,0.08) to (3.45,0.08);
    \fill[teal!50] (3.9,0) circle (2pt);
    \fill[teal] (4.9,0) circle (2.3pt) node[below=5pt,teal,font=\scriptsize] {$\tau_3$};
    \draw[teal,-{Stealth[length=4pt]},bend left=35] (3.9,0.08) to (4.85,0.08);
    \fill[rust!50] (1.9,0.95) circle (2pt);
    \fill[rust] (3.8,1.20) circle (2.3pt) node[above=2pt,rust,font=\scriptsize] {$\tau_{\mathrm{nr}}\in\HH$};
    \draw[rust,-{Stealth[length=4pt]},bend left=18] (1.96,0.99) to (3.72,1.19);
    \fill[rust!50] (1.9,-0.95) circle (2pt);
    \fill[rust] (3.8,-1.18) circle (2.3pt) node[below=2pt,rust,font=\scriptsize] {$\bar\tau_{\mathrm{nr}}$};
    \draw[rust,-{Stealth[length=4pt]},bend right=18] (1.96,-0.99) to (3.72,-1.17);
    \node[ink!80,font=\scriptsize,align=center] at (2.8,-2.10) {$\psi(\bar w)=\overline{\psi(w)}$, fixes $0,\infty$,\\places critical values at $\frac{\sigma_i(\alpha)}{\alpha}-1$};
  \end{scope}
\end{tikzpicture}
\caption{Geometric core of Theorem~\ref{thm:A}: pole splitting creates
the required signature of simple critical values, and a
conjugation-equivariant homeomorphism $\psi$ followed by genus-$0$
uniformization moves them to $\tau_i=\sigma_i(\alpha)/\alpha-1$ while
preserving interlacing and positive residues.}\label{fig:branched}
\end{figure}

We first record the double-zero nonsingularity lemma that powers both
Theorem~\ref{thm:A} and Theorem~\ref{thm:C}.

\begin{lemma}[Hermite partial-fraction nonsingularity]\label{lem:hermite}
Let $d\ge1$, let $n_1,\dots,n_{2d}\in\Z_{\ge0}$ be distinct, and let
$x_1,\dots,x_d\in\C$ be distinct points with $1+n_j x_i\ne0$ for all
$i,j$. If $u\in\C^{2d}$ satisfies
\[
  \sum_{j=1}^{2d}\frac{u_j}{1+n_j x_i}=0,\qquad
  \sum_{j=1}^{2d}\frac{-n_j u_j}{(1+n_j x_i)^2}=0
  \qquad(1\le i\le d),
\]
then $u=0$.
\end{lemma}

\begin{proof}
Set $P(z)=\prod_{j=1}^{2d}(1+n_j z)$ and
$R(z)=P(z)\sum_{j=1}^{2d}\frac{u_j}{1+n_j z}=\sum_{j=1}^{2d} u_j
\prod_{k\ne j}(1+n_k z)$. Then $\deg R\le 2d-1$, while at each $x_i$ we
have $R(x_i)=R'(x_i)=0$. Counting roots with multiplicity gives at least
$2d$ roots, so $R\equiv0$. For every $j$ with $n_j>0$, evaluating
$R(-1/n_j)=0$ yields $u_j\prod_{k\ne j}(1-n_k/n_j)=0$, hence $u_j=0$. If
some index $j_0$ has $n_{j_0}=0$, then $0=R(0)=u_{j_0}$, so $u=0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The implication $(2)\Rightarrow(3)$ is immediate, and $(3)\Rightarrow(1)$
follows from Proposition~\ref{prop:nie}: $\lambda(P)=\frac12-r\alpha$
must be its largest real conjugate, and $r>0$ reverses the real order.

We prove $(1)\Rightarrow(2)$. When $d=1$, write $\alpha=A/B$ with
$A,B\in\Z_{\ge1}$ and take $c_0=1$, i.e., $q=mB$ low colors and $mB$
singleton high blocks (size $1$). Then $S_c(z)\equiv1$ and
$f_c(z)=(1-z)^2+z^2$ achieves its unique minimum $1/2$ at $t=1/2\in\Q=K$,
giving $\lambda(P)=\frac12-\frac{1}{4mB}=\frac12-\frac{\alpha}{mL}$ with
$L=4A$.

Assume now $d\ge2$, with $r\ge1$ real embeddings and $s\ge0$ nonreal
conjugate pairs ($d=r+2s$). Order the embeddings $\sigma_1,\dots,\sigma_d$
of $K$ so that $\sigma_1=\mathrm{id}$,
\[
  \alpha=\sigma_1(\alpha)<\sigma_2(\alpha)<\dots<\sigma_r(\alpha),
\]
and $\sigma_{r+2k-1},\sigma_{r+2k}$ ($1\le k\le s$) are conjugate pairs
with $\operatorname{Im}\sigma_{r+2k-1}(\alpha)>0$. Identify
$E=\R^r\times\C^s$ with the conjugation-invariant real subspace of $\C^d$,
and write $\iota(x)=(\sigma_i(x))_{i=1}^d$.

\emph{Step 1: Continuous-pole signature construction.} Consider functions
$F(u)=u^2/S(u)$ with $S(u)=\sum_{j=1}^{2d} a_j/(1+\rho_j u)$ ($a_j>0$,
$0<\rho_1<\dots<\rho_{2d}$). Start from $S_0(u)=1/(1+u)$, for which
$F_0(u)=u^2(1+u)$ and $F_0'(u)=u(2+3u)$. Choose $2d-1$ distinct negative
poles $p_j=-1/\rho_j\notin\{-1,-2/3\}$ consisting of $r-1$ poles in
$(-2/3,0)$ (where $F_0>0$ and $F_0'<0$), $s$ poles in $(-\infty,-1)$
(where $F_0'>0$), and $d+s$ spare poles in $(-\infty,-1)\cup(-2/3,0)$,
all chosen so that the $2d-1$ values $F_0(p_j)$ are pairwise distinct
and distinct from $F_0(-2/3)=4/27$.

Set $S_\delta(u)=\frac{1}{1+u}+\sum_{j=1}^{2d-1}\frac{\delta^2}{1+\rho_j u}$
for small $\delta>0$. Near each $p=p_j$, put $u=p+\delta v$. The $j$th
new summand in $S_\delta$ is $\delta/(\rho_j v)$ with $u$-derivative
$-1/(\rho_j v^2)$, while all other new terms and derivatives are
$O(\delta^2)$. Thus, writing $A=p^2/(\rho_j S_0(p)^2)>0$,
\[
  F_\delta'(p+\delta v)
  =\frac{2u S_\delta-u^2 S_\delta'}{S_\delta^2}
  \longrightarrow F_0'(p)+\frac{A}{v^2},
  \qquad
  F_\delta(p+\delta v)
  =F_0(p)+\delta\!\left(F_0'(p)v-\frac{A}{v}\right)+O(\delta^2)
\]
holomorphically in $(\delta,v)$ near $(0,v_0)$ for either simple nonzero
root $v_0$ of $v^2=-A/F_0'(p)$. At $v=v_0$, the linear critical-value
shift is $2\delta F_0'(p)v_0\ne0$. By the holomorphic Implicit Function
Theorem and conjugation uniqueness:
\begin{itemize}
\item each of the $r-1$ poles in $(-2/3,0)$ produces two simple real
critical points with positive critical values; pick one from each and
order them so $0<F_\delta(u_2)<\dots<F_\delta(u_r)$;
\item each of the $s$ poles in $(-\infty,-1)$ produces a simple nonreal
conjugate pair of critical points with genuinely nonreal conjugate
critical values; pick all $s$ pairs with
$\operatorname{Im}F_\delta(u_{r+2k-1})>0$.
\end{itemize}
For sufficiently small $\delta>0$, the $d-1$ selected critical points
$u_2,\dots,u_d$ are simple, nonzero, avoid all poles and zeros of
$S_\delta$, and have pairwise distinct critical values.

\emph{Step 2: Real branched-cover deformation.} Let $F=F_\delta:\widehat\C\to\widehat\C$
(degree $2d+2$). Its zeros are a double zero at $0$ and $2d$ simple
negative zeros $p_1'<\dots<p_{2d}'<0$; its poles are a triple pole at
$\infty$ and $2d-1$ simple negative poles $\xi_1<\dots<\xi_{2d-1}<0$
strictly interlacing $p_1'<\xi_1<p_2'<\dots<\xi_{2d-1}<p_{2d}'<0$; and
$F>0$ on $(0,\infty)$.

Put $\tau_i=\sigma_i(\alpha)/\alpha-1$ ($2\le i\le d$). By hypothesis~(1),
$0<\tau_2<\dots<\tau_r$ and the $s$ points $\tau_{r+2k-1}\in\HH$ are
pairwise distinct. Construct an orientation-preserving homeomorphism
$\psi:\widehat\C\to\widehat\C$ commuting with complex conjugation,
fixing $0$ and $\infty$, preserving $(0,\infty)$ and $\HH$, and mapping
$F(u_i)\mapsto\tau_i$ ($2\le i\le d$): first choose a strictly increasing
homeomorphism $h:\R\to\R$ fixing $0$ and sending $F(u_i)\mapsto\tau_i$
($2\le i\le r$), extend to $\C$ by $x+iy\mapsto h(x)+iy$, and then
post-compose with a compactly supported orientation-preserving
homeomorphism of $\HH$ moving the $s$ upper-half-plane values to
$\tau_{r+2k-1}$, extended to $\overline\HH$ by conjugation.

Set $G=\psi\circ F:\widehat\C\to\widehat\C$, and let $B\subset\widehat\C$
be its finite set of branch values. Pull back the complex structure of
$\widehat\C\setminus B$ along the unbranched covering
$G:\widehat\C\setminus G^{-1}(B)\to\widehat\C\setminus B$
(Forster~\cite[Theorem~4.6]{For}). Around each $b\in B$, take a small
disk avoiding $B\setminus\{b\}$; each component over the punctured disk
is a finite unbranched covering of some degree $e$, admitting a local
coordinate $\zeta$ in which the target coordinate is $\zeta^e$
(\cite[Theorems~5.10(ii) and~8.4]{For}), extending by $\zeta=0$ at the
missing point. This defines a compact Riemann surface $X$ of topological
(hence analytic, \cite[Remark after Theorem~19.14]{For}) genus~$0$ on
which $G:X\to\widehat\C$ is holomorphic. Since $G(\bar u)=\overline{G(u)}$,
complex conjugation $\sigma(u)=\bar u$ is antiholomorphic on
$X\setminus G^{-1}(B)$ and extends antiholomorphically across the
isolated points of $G^{-1}(B)$ by Riemann's removable singularity theorem.

By genus-$0$ uniformization (\cite[Corollary~16.13]{For}), there exists a
biholomorphism $\phi:X\xrightarrow{\sim}\widehat\C$. Post-composing $\phi$
with the unique M\"obius map sending $(\phi(0),\phi(1),\phi(\infty))$ to
$(0,1,\infty)$, the antiholomorphic involution
$\tilde\sigma=\phi\circ\sigma\circ\phi^{-1}$ fixes $0,1,\infty$; hence
$z\mapsto\overline{\tilde\sigma(z)}$ is a M\"obius map fixing $0,1,\infty$
and is therefore the identity, so $\phi(\bar u)=\overline{\phi(u)}$.
Because $\phi|_{\R}$ is a homeomorphism fixing $0$ and $1$, it is
strictly increasing.

Define $\widetilde F:=G\circ\phi^{-1}:\widehat\C\to\widehat\C$. Then
$\widetilde F\in\R(u)$ preserves all zero/pole multiplicities and the
strict interlacing $\tilde p_1<\tilde\xi_1<\dots<\tilde\xi_{2d-1}<\tilde
p_{2d}<0$, satisfies $\widetilde F>0$ on $(0,\infty)$, and has $d-1$
simple critical points $\tilde u_i=\phi(u_i)$ with
$\widetilde F(\tilde u_i)=\tau_i$ ($2\le i\le d$). Set
$\widetilde S(u):=u^2/\widetilde F(u)$. It is a proper rational function
with simple negative poles $\tilde p_j=-1/\tilde\rho_j$
($\tilde\rho_j>0$), interlacing simple zeros $\tilde\xi_j$, and
$\widetilde S>0$ on $(0,\infty)$. Moving left from $0$, $\widetilde S$
changes sign once at each pole and once at each zero, so immediately to
the right of every $\tilde p_j$ it tends to $+\infty$. Every residue is
therefore positive:
\[
  \widetilde S(u)=\sum_{j=1}^{2d}\frac{\tilde a_j}{1+\tilde\rho_j u},
  \qquad \tilde a_j,\tilde\rho_j>0.
\]

\emph{Step 3: Restoring integer block sizes.} For $\varepsilon$ in a
small open interval around $0$, consider
\[
  f_{\varepsilon,\rho,a}(u)=(1-\varepsilon u)^2
  +\frac{u^2}{\sum_{j=1}^{2d} a_j/(1+\rho_j u)}.
\]
At $(0,\tilde\rho,\tilde a)$, $u_1=0$ is a simple critical point with
value $v_1=1$, and $\tilde u_2,\dots,\tilde u_d$ are simple critical
points with values $v_i=1+\tau_i=\sigma_i(\alpha)/\alpha$. By the
Implicit Function Theorem, these $d$ critical points and values continue
smoothly nearby. Define $\Phi:(\varepsilon,\rho,a)\mapsto
\bigl(v_i-\frac{\sigma_i(\alpha)}{\alpha}v_1\bigr)_{i=2}^d\in
E_0:=\R^{r-1}\times\C^s$. At $(0,\tilde\rho,\tilde a)$, $v_1\equiv1$
independently of $a$, while by the Envelope Theorem,
\[
  \frac{\partial\Phi_i}{\partial a_j}
  =-\frac{\tilde u_i^2}{\widetilde S(\tilde u_i)^2}
   \frac{1}{1+\tilde\rho_j\tilde u_i}
  \qquad(2\le i\le d,\ 1\le j\le 2d).
\]
Any $(d-1)\times(d-1)$ submatrix has nonzero Cauchy determinant. Freezing
$d+1$ coordinates of $a$ at $\tilde a_j$ therefore produces an invertible
real-linear map $\R^{d-1}\to E_0$. Put
$\eta=\min\{\min_j\tilde\rho_j,\min_{i\ne j}|\tilde\rho_i-\tilde\rho_j|\}>0$.
For any sufficiently large integer $H>3/\eta$, nearest-integer rounding
$n_j=\operatorname{round}(H\tilde\rho_j)$ gives distinct positive
integers with $|n_j/H-\tilde\rho_j|\le 1/(2H)$, and the IFT produces
$a(H)\in\R_{>0}^{2d}$ close to $\tilde a$ (with
$\frac12\tilde a_j<a_j(H)<2\tilde a_j$) solving $\Phi(1/H,n/H,a(H))=0$.

At $(0,\tilde\rho,\tilde a)$, $u_1(0,\rho,a)\equiv0$,
$\partial_{u\varepsilon}^2 f=-2$, and $\partial_{uu}^2 f=2/\widetilde S(0)>0$,
so $u_1(1/H,n/H,a(H))=\widetilde S(0)/H+O(H^{-2})>0$ for large $H$.
Rescaling $z=u/H$ and setting $c_j^0=a_j(H)/H^2>0$ gives
$S_{c^0}(z)=\sum_{j=1}^{2d} c_j^0/(1+n_j z)$ whose function $f_{c^0}$ has
positive critical point $x_1^0=u_1/H>0$ (the unique global minimizer in
$(0,1)$ by Lemma~\ref{lem:core}(1)), $d-1$ additional critical points
$x_i^0=u_i/H$, and critical values $y_i^0=r_0\sigma_i(\alpha)$ with
$r_0=v_1/\alpha>0$.

\emph{Step 4: Hermite interpolation and rational descent.} For
$(x,y)\in E^2$ near $(x^0,y^0)$, the equations $f_u(x_i)=y_i$ and
$f_u'(x_i)=0$ ($1\le i\le d$) are equivalent to the linear system
\begin{equation}\label{eq:hermite}
  \sum_{j=1}^{2d}\frac{u_j}{1+n_j x_i}=B_i,\qquad
  \sum_{j=1}^{2d}\frac{-n_j u_j}{(1+n_j x_i)^2}=C_i,
\end{equation}
where $\Delta_i=y_i-(1-x_i)^2$, $B_i=x_i^2/\Delta_i$, and
$C_i=2B_i/x_i+2(x_i-1)B_i^2/x_i^2$. By Lemma~\ref{lem:hermite}, the
system~\eqref{eq:hermite} has a unique solution $u\in\R^{2d}$ (real by
conjugation), varying continuously with $(x,y)$ and equal to $c^0$ at
$(x^0,y^0)$. Choose an open product $U\times V\subset E^2$ around
$(x^0,y^0)$ on which $u_j>0$ (and $\frac12\tilde a_j<H^2 u_j<2\tilde a_j$,
used in Section~\ref{sec:accum}), $x_1,y_1\in(0,1)$, the $x_i$ are
distinct, and all denominators $x_i$, $1+n_j x_i$, and
$\Delta_i=y_i-(1-x_i)^2$ remain nonzero.

Choose a rational $r=A/B\in\Q_{>0}$ sufficiently close to $r_0$ that
$r\iota(\alpha)\in V$, and choose $t\in K$ with $\iota(t)\in U$ (using
the density of $\iota(K)$ in $E$: the images of a power basis are
$\R$-independent by the Vandermonde determinant). All conjugates of $t$
are distinct, so $\Q(t)=K$. The $\Q$-linear map
$\Q^{2d}\to K^2$, $u\mapsto(S_u(t),S_u'(t))$, is injective by applying
every embedding and Lemma~\ref{lem:hermite}, hence bijective by equal
dimensions. Its unique rational solution $u\in\Q^{2d}$ for $(B_1,C_1)\in K^2$
matches all conjugate targets and coincides with the positive real
solution, so $u\in\Q_{>0}^{2d}$.

Let $Q\in\Z_{\ge1}$ clear all denominators of $u_j/(n_j+1)$. For each
$M\ge1$, the block palette $P$ with $q=MQ$ low colors and $MQ u_j/(n_j+1)$
blocks of size $n_j+1$ has density $\lambda(P)=\frac12-\frac{A\alpha}{2BMQ}\in\specatt$
by Lemma~\ref{lem:core}(1) and~\cite[Proposition~9 (via Lemmas~1 and~7) and Lemma~10]{Tes}.
Setting $M=Am$ and $L=2BQ$ yields $\frac12-\frac{\alpha}{mL}\in\specatt$
for every $m\ge1$.
\end{proof}

\section{Rational accumulation points below \texorpdfstring{$1/2$}{1/2}: proof of Theorem~\ref{thm:B}}\label{sec:accum}

\emph{Roadmap.} To move the exact direction theorem below $1/2$ to
$\ell_k=\frac12(1-k^{-2})$ for every $k\ge30$, we place $k$ identical
copies of a Theorem~\ref{thm:A} block palette $P_0$ in ordered groups,
allowing all upward cross-group pairs and applying $P_0$'s block rule on
same-group pairs whenever the third color lies in a different group.
Three pieces close the proof: (i) joint Schur-complement convexity forces
the unique symmetric optimizer (so the palette is reduced for KPSS);
(ii) any palette of Lagrangian $>1/3$ contains a three-color witness
whose symmetrization has five reversible first-to-second pairs forming a
spanning tree on the six formal signed positions of a distinguished word,
lifting coordinatewise to any finite product of symmetrizations with at
most five edges ($C=10$ subtypes); and (iii) a completing-the-square
tangent bound on the homogeneous cubic loss derivative forces pure-mass
concentration for all $k\ge30$, after which taking the minimum local
label over the six signed positions yields a direct homomorphism into the
grouped palette, triggering KKLT Theorem~16.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \begin{scope}[shift={(0,0)}]
    \node[ink,font=\bfseries\small] at (3.6,2.55) {Grouped palette $P^{(k)}(P_0)$ ($k\ge30$)};
    \foreach \i/\x in {1/0.0, 2/1.9, 3/3.8}{
      \draw[ink,fill=teal!10,rounded corners=3pt,line width=0.8pt] (\x,0) rectangle ++(1.5,1.45);
      \node[ink,font=\scriptsize\bfseries] at (\x+0.75,1.2) {Group $\i$};
      \draw[ink!60,fill=ink!8,rounded corners=1pt] (\x+0.10,0.14) rectangle ++(1.30,0.36)
        node[midway,font=\tiny] {low ($q$)};
      \draw[teal,fill=teal!22,rounded corners=1pt] (\x+0.10,0.58) rectangle ++(1.30,0.40)
        node[midway,font=\tiny] {high blocks};
    }
    \node[ink] at (5.70,0.72) {$\cdots$};
    \draw[ink,fill=teal!10,rounded corners=3pt,line width=0.8pt] (6.10,0) rectangle ++(1.20,1.45);
    \node[ink,font=\scriptsize\bfseries] at (6.70,1.2) {Grp $k$};
    \draw[ink!60,fill=ink!8,rounded corners=1pt] (6.20,0.14) rectangle ++(1.00,0.36);
    \draw[teal,fill=teal!22,rounded corners=1pt] (6.20,0.58) rectangle ++(1.00,0.40);
    \draw[rust,line width=1pt,-{Stealth[length=4pt]},bend left=22] (1.35,1.52) to (2.15,1.52);
    \node[rust,above=6pt,font=\scriptsize] at (1.75,1.58) {$i_1<i_2$: free};
    \draw[teal,line width=0.9pt,-{Stealth[length=4pt]},bend right=25] (2.65,-0.08) to (4.55,-0.08);
    \node[teal,below=10pt,font=\scriptsize,align=center] at (3.6,-0.28) {$i_1=i_2\ne i_3$: local $P_0$ rule;\\$i_1=i_2=i_3$: forbidden (loss $\sum x_i^3$)};
  \end{scope}

  \begin{scope}[shift={(8.4,0)}]
    \node[ink,font=\bfseries\small] at (2.8,2.55) {5-edge tree $W_S$ ($C=10$ subtypes)};
    \draw[ink,fill=ink!6,rounded corners=4pt] (0.1,-0.1) rectangle (5.5,1.70);
    \coordinate (s3p) at (2.8,0.85);
    \coordinate (s1)  at (1.5,1.18);
    \coordinate (s2)  at (0.65,0.48);
    \coordinate (s1p) at (4.1,1.18);
    \coordinate (s3)  at (4.95,0.48);
    \coordinate (s2p) at (2.8,0.18);
    \draw[ink!75,line width=0.9pt] (s3p)--(s1)--(s2) (s3p)--(s1p)--(s3) (s3p)--(s2p);
    \foreach \pt/\lab/\pos in {s3p/{s_3'}/above, s1/{s_1}/above, s2/{s_2}/below, s1p/{s_1'}/above, s3/{s_3}/below, s2p/{s_2'}/right}{
      \fill[teal] (\pt) circle (2.2pt);
      \node[ink,font=\scriptsize,\pos=2pt] at (\pt) {$\lab$};
    }
    \node[rust,font=\scriptsize,align=center] at (2.8,-0.68) {Tangent bound ($k\ge 30$): $p_i\le 0.9a\Rightarrow D(p_i,v_i)\ge a^3/800$\\$\Longrightarrow p_i>0.9/k \Longrightarrow$ min local label maps $T\to P$};
  \end{scope}
\end{tikzpicture}
\caption{Architecture of Theorem~\ref{thm:B}: the $k$-group block palette
$P^{(k)}(P_0)$ (left) and the five-edge synchronized tree $W_S$ on the
six formal signed positions driving the product-rounding descent for
$k\ge30$ (right).}\label{fig:grouped}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Fix an integer $k\ge30$. The ``if'' direction follows immediately from
Proposition~\ref{prop:nie}: if $\ell_k-\frac{\alpha}{mL}=\lambda(P)$ for
a finite palette $P$, then $\ell_k-\frac{\alpha}{mL}$ is the largest of
its real conjugates, so $\alpha$ is the smallest of its real conjugates.
We now prove the ``only if'' direction.

\emph{Step 1: Grouped palette and loss reduction.} Let $P_0=P(q;n_1,\dots,n_m)$
be a block palette on $N=|V(P_0)|$ colors with block-start map $s(r)$.
Define $P=P^{(k)}(P_0)$ on $[k]\times V(P_0)$ with group projection
$g(i,\ell)=i$ by allowing $((i_1,\ell_1),(i_2,\ell_2),(i_3,\ell_3))$ if
and only if either $i_1<i_2$, or ($i_1=i_2\ne i_3$ and
$(\ell_1,\ell_2,\ell_3)\in P_0$).

Given a probability distribution on $V(P)$ with group masses $x_i$
($\sum x_i=1$) and conditional high-block masses $t_i\in[0,1]$, set
$s_i=(\sum_{j\ne i}x_j t_j)/(1-x_i)$ when $x_i<1$ (assigning $s_i=0$
arbitrarily when $x_i=1$). Conditioned on $i_1=i_2=i\ne i_3$, the third
color is high with probability $s_i$. Applying equal splitting within low
colors and within each high block, followed by Cauchy--Schwarz across
blocks (exactly as in~\cite[Lemma~10]{Tes}), minimizes $1-2w(P,p)$ at
fixed $(x,t)$ to
\begin{equation}\label{eq:groupedloss}
  L(x,t)=\sum_{i=1}^k x_i^3+\frac1q M(x,t),\qquad
  M(x,t)=\sum_{i=1}^k x_i^2(1-x_i)\!\left((1-t_i)^2+\frac{t_i^2}{S_c(s_i)}\right),
\end{equation}
where each summand of $M$ extends continuously by $0$ at $x_i=1$ (since
$(1-t_i)^2+t_i^2/S_c(s)\in[0,1+1/S_c(1)]$), and color-level equality is
unique whenever $0<x_i<1$ and $s_i<1$ for every $i$.

\emph{Step 2: Global optimality, uniqueness, and KPSS reducedness.}
If $d=1$ ($\alpha=A/B\in\Q_{>0}$), take $c_0=1$ ($q=M_{\mathrm{mult}}B$
low colors and $q$ singleton high blocks), so $S_c\equiv1$,
$t_*:=\arg\min_{[0,1]}f_c=1/2$, and $b:=f_c(t_*)=1/2$. Every group
with $0<x_i<1$ uniquely minimizes $(1-t_i)^2+t_i^2$ at $t_i=1/2$ with
value $1/2$, and $\sum_i[x_i^3+\frac{1}{2q}x_i^2(1-x_i)]$ has second
derivative $6x_i+(1-3x_i)/q>0$ on $[0,1]$ for all $q\ge1$, forcing the
unique global minimum at $x_i=1/k$, $t_i=1/2$, with
$\lambda(P)=\ell_k-\frac{k-1}{4k^2q}=\ell_k-\frac{k-1}{2k^2q}b$.

Assume now $d\ge2$. Fix parameters in the order: $k$, then $H$
sufficiently large in terms of $k$ and $\alpha$, then the Step~4
rational vector $c$ of Theorem~\ref{thm:A} satisfying
$\frac12\tilde a_j<H^2c_j<2\tilde a_j$ for every $j$ (writing
$t_*:=\arg\min_{[0,1]}f_c\in(0,1)$ and $b:=f_c(t_*)\in(0,1)$), and
finally denominator multiples $q$ sufficiently large in terms of
$(k,H,\alpha)$. At the symmetric point $(x_i=1/k,\,t_i=t_*)$ we have
$L=k^{-2}+\frac{k-1}{k^2q}b$. The exact identity
\begin{equation}\label{eq:cubeid}
  \sum_{i=1}^k x_i^3-\frac1{k^2}
  =\sum_{i=1}^k\!\left(x_i-\frac1k\right)^2\!\left(x_i+\frac2k\right)
  \ge \frac2k\|x-\mathbf 1/k\|_2^2
\end{equation}
forces every global minimizer $(x,t)$ to satisfy
$\|x-\mathbf 1/k\|_\infty\le\frac{1}{2k}$ for all sufficiently large $q$.
For any such $x$ and any minimizer $t$, replacing $t_i$ by $0$ weakly
decreases every $s_\ell$ ($\ell\ne i$) and hence weakly decreases every
other summand in $M$ (as $S_c$ decreases). Thus
$(1-t_i)^2+t_i^2/S_c(s_i)\le 1$, which implies
$t_i\le 2S_c(s_i)/(1+S_c(s_i))\le 2S_c(0)=O_\alpha(H^{-2})$.

On $[0,2S_c(0)]$, $g(s):=1/S_c(s)$ satisfies $g(s)\asymp_\alpha H^2$,
$0\le g'(s)=O_\alpha(H^3)$, and $|g''(s)|=O_\alpha(H^4)$ (noting
$g''=(2(S_c')^2-S_c S_c'')/S_c^3\le0$ by Cauchy--Schwarz). Put
$w_i=x_i^2(1-x_i)\asymp k^{-2}$ on the convex box
$B_{k,H}=\{x\in\Delta_k:\|x-\mathbf 1/k\|_\infty\le\frac{1}{2k}\}
\times[0,2S_c(0)]^k$. Differentiating $M$:
\[
  \frac{\partial^2 M}{\partial t_a^2}
  =w_a(2+2g(s_a))+\sum_{i\ne a}w_i t_i^2 g''(s_i)\!\left(\frac{x_a}{1-x_i}\right)^2
  =\Omega_\alpha(k^{-2}H^2)+O_\alpha(k^{-3}),
\]
and for $a\ne b$,
$\frac{\partial^2 M}{\partial t_a\partial t_b}=O_\alpha(k^{-2}H)+O_\alpha(k^{-3})$.
Choosing $H$ large relative to $k$ and $\alpha$ makes the diagonal
dominate the off-diagonal terms and yields
$\nabla_{tt}M\succeq\gamma_0 k^{-2}H^2 I$ uniformly on $B_{k,H}$, so
$L_{tt}\succeq\frac{\gamma_0 H^2}{k^2q}I$. Meanwhile $6x_i\ge 3/k$ gives
$\nabla_{xx}L\succeq\frac2k I$ for large $q$, and every entry of
$\nabla_{xt}M$ is $O_\alpha(k^{-1})$, so
$\|L_{xt}\|_{\mathrm{op}}=O_\alpha(q^{-1})$ and the Schur-complement
correction $L_{xt}^{\mathsf T}L_{xx}^{-1}L_{xt}$ has norm $O_{k,H}(q^{-2})$
against the $\Omega_{k,H}(q^{-1})$ lower bound on $L_{tt}$. Hence $L$ is
jointly strictly convex on $B_{k,H}$ for all $q\ge q_1(k,H,\alpha)$, so
it has a unique global minimizer on $\Delta_k\times[0,1]^k$, which by
$S_k$-symmetry satisfies $x_i=1/k$ and $t_i=t$. At this symmetric locus,
\[
  \frac{\partial M}{\partial t_a}
  =\frac{k-1}{k^3}\!\left(2(t-1)+2t g(t)+(k-1)t^2 g'(t)\frac{1}{k-1}\right)
  =\frac{k-1}{k^3}f_c'(t),
\]
so $t=t_*$ and $\lambda(P)=\ell_k-\frac{k-1}{2k^2q}b$.

In both cases $d=1$ and $d\ge2$, the unique global maximizer
$p^*\in\operatorname{int}(\Delta_{V(P)})$ assigns strictly positive
weight to every color (as $x_i^*=1/k\in(0,1)$ and $s_i^*=t_*<1$) and
hence to every allowed word. Any proper subpalette $Q\subsetneq P$
achieving $\lambda(Q)=\lambda(P)$ would have its optimal weighting extend
by zeros to a maximizer of $P$, contradicting uniqueness and strict
positivity of $p^*$. Thus $\lambda(Q)<\lambda(P)$ for every proper
subpalette $Q\subsetneq P$, so $P$ is reduced in the sense of KPSS.

\emph{Step 3: Three-color five-edge tree witness for $\lambda(A)>1/3$.}
Write $G(\sym A)$ for the first-to-second projection of $\sym A$. Its
edges are reversible: each word $(a,b,c)\in A$ generates the six signed
permutations
$(a,b,c),(b,a,c'),(a',c,b),(c,a',b'),(b',c',a),(c',b',a')\in\sym A$,
creating the reversible pairs $ab$, $a'c$, $b'c'$ in $G(\sym A)$. We
claim that every palette $A$ with $\lambda(A)>1/3$ contains a subpalette
$A_0\subseteq A$ on at most $3$ colors and a word $s=(s_1,s_2,s_3)\in\sym A_0$
for which $G(\sym A_0)$ contains the five reversible pairs
\begin{equation}\label{eq:fivetree}
  s_1s_2,\qquad s_1's_3,\qquad s_2's_3',\qquad s_3's_1,\qquad s_3's_1'
\end{equation}
(allowing identifications among the six positions). The first three pairs
are automatic from the six signed permutations of $s$, and the last two
connect all six formal positions $\{s_1,s_2,s_3,s_1',s_2',s_3'\}$ into a
single spanning tree rooted at $s_3'$.

To prove the claim, draw three colors $(c_1,c_2,c_3)$ independently from
an optimal distribution $\mu$ of $A$. The expected number of permutations
$\pi\in S_3$ for which $(c_{\pi(1)},c_{\pi(2)},c_{\pi(3)})\in A$ is
$6\lambda(A)>2$, so some draw admits at least three permutations. Keep
any three of those permutations as formal words on $\{1,2,3\}$. Under
renaming of $\{1,2,3\}$, the $\binom63=20$ three-element subsets of $S_3$
split into four disjoint $S_3$-orbits:
\[
\begin{array}{@{}lclll@{}}
\toprule
\text{Formal words} & \text{Orbit size} & s=(s_1,s_2,s_3) & s_3's_1 & s_3's_1' \\
\midrule
123,\ 132,\ 213 & 6 & (3',2',1) & 1'3' & 1'3 \\
123,\ 132,\ 231 & 6 & (3',2',1) & 1'3' & 1'3 \\
123,\ 213,\ 312 & 6 & (2,1,3)   & 3'2  & 3'2' \\
123,\ 231,\ 312 & 2 & (1',3,2)  & 2'1' & 2'1 \\
\bottomrule
\end{array}
\]
The four orbits are disjoint because the first three have exactly one
slot containing all three letters (in positions $2$, $3$, and $1$
respectively) while the fourth has all three slots distinct, and
$6+6+6+2=20$. In every row, the listed symmetrized word $s$ and both
connecting pairs $s_3's_1, s_3's_1'$ occur in the symmetrization of the
three words (e.g., in row~1, $132$ supplies $(3',2',1)$, $213$ supplies
$1'3'$, and $123$ supplies $1'3$). Substituting the drawn colors
$(c_1,c_2,c_3)$ for $(1,2,3)$ commutes with primes and preserves all
symmetrized words even when colors coincide, proving the claim on
$A_0:=A[\{c_1,c_2,c_3\}]$.

Now let $S=\prod_j\sym Q_j$ be any nonempty finite product where each
$Q_j$ contains such a $\le3$-color witness. Choosing the distinguished
word $s^{(j)}$ independently in each factor and taking the coordinatewise
product produces a word $s=(s_1,s_2,s_3)\in S$ together with all six of
its signed permutations (with primes acting coordinatewise) and all five
reversible pairs~\eqref{eq:fivetree} in $G(S)$ (since a third coordinate
can be chosen separately in each factor), independent of the number of
factors. Taking a spanning tree $W_S$ of the quotient of the five
edges~\eqref{eq:fivetree} on the distinct vertices of
$\{s_1,s_2,s_3,s_1',s_2',s_3'\}$ yields a connected graph with at most
$5$ reversible edges; even if all six positions coincide into a single
color, $G(S)$ still contains the reversible loop $(s_1,s_1)$.

\emph{Step 4: Homogeneous cubic loss, $k\ge30$ tangent bound, and product
rounding.} For any finite palette $T$, define the \emph{homogeneous cubic
loss polynomial}
\[
  \mathcal D_T(p):=\Bigl(\sum_{x\in V(T)}p_x\Bigr)^3-2w(T,p),\qquad
  D_x(T,p):=\frac{\partial\mathcal D_T}{\partial p_x}(p)
           =3\Bigl(\sum_a p_a\Bigr)^2-2\frac{\partial w(T,p)}{\partial p_x}.
\]
On $\Delta_{V(T)}$, $\mathcal D_T(\mu)=1-2w(T,\mu)$, and at a
full-support optimal $\mu$, Euler's identity gives
$D_x(T,\mu)=3(1-2\lambda(T))$. Set $C:=10$ and $a:=1/k\le 1/30$. Choose
$q\ge q_0(k,c,\alpha)$ large enough (depending on $k,H,\alpha$ for
$d\ge2$ and on $k,\alpha$ for $d=1$; in particular
$\lambda(P)>\frac12(1-\frac{1}{900})-\frac{1}{100}>1/3$) and
$\varepsilon_0>0$ small enough that
\[
  \Delta_0:=\frac{k-1}{k^2q}b+\varepsilon_0<\frac{a^3}{1000}.
\]
Suppose $T$ admits $\mu\in\Delta_{V(T)}$ with
\begin{equation}\label{eq:roundhyp}
  \delta:=\mathcal D_T(\mu)\le 1-2\lambda(P)+\varepsilon_0,\qquad
  D_x(T,\mu)\le 3(1-2\lambda(P))+\varepsilon_0 \quad(\forall x\in V(T)),
\end{equation}
and suppose $\phi:T\times S\to P$ is a homomorphism. We prove $T\to P$.
\begin{itemize}
\item \emph{Acyclicity:} The first-to-second projection of $P$ strictly
increases in lexicographic order on $(g,\ell)$. A directed cycle of
length $r$ in $T$, paired with an alternating walk on any reversible edge
(or constant walk on a reversible loop) of $G(S)$, would give a closed
directed walk of length $2r$ in $T\times S$, impossible. Hence $T$'s
first-to-second projection is acyclic,
$L(a,b,c):=1-\mathbf 1_T(a,b,c)-\mathbf 1_T(b,a,c)\in\{0,1\}$, and as
homogeneous cubics $\mathcal D_T(p)\equiv\sum_{a,b,c}p_a p_b p_c L(a,b,c)$,
so $D_x(T,\mu)=\sum_{y,z}\mu_y\mu_z(L(x,y,z)+L(y,x,z)+L(y,z,x))$.
\item \emph{Tree subtypes ($C=10$):} Order the $\le5$ edges of $W_S$
outward from $s_1$ as $e_1,\dots,e_r$ so each $e_t=(u_t,w_t)$ has $u_t$
already connected to $s_1$ by $\{e_1,\dots,e_{t-1}\}$. Call $x\in V(T)$
\emph{pure} if $g(\phi(x,y))$ is constant on
$\{s_1,s_2,s_3,s_1',s_2',s_3'\}$ and \emph{impure} otherwise. Put
$g_0(x):=g(\phi(x,s_1))$, let $P_i\subseteq V(T)$ be the set of pure
colors with $g_0(x)=i$, and let $p_i=\mu(P_i)$ and $v_i$ be the pure and
impure masses with $g_0(x)=i$ (so $\sum_i(p_i+v_i)=1$). Partition impure
colors of initial group $i$ into at most $C=10$ subtypes by the least
index $t$ where $g(\phi(x,u_t))\ne g(\phi(x,w_t))$ (note
$g(\phi(x,u_t))=i$) and the sign of $g(\phi(x,w_t))-i$. Two colors of the
same subtype cannot have a first-to-second arc between them in either
direction in $T$: using the orientation of $e_t$ in $S$ placing the
strictly larger group first gives a forbidden group decrease in $P$.
\item \emph{Disjoint loss events and completing-the-square tangent bound:}
Under $(X,Y,Z)\sim\mu^{\otimes 3}$, the three events (i) all three pure
in group $i$ (prob $\sum p_i^3$), (ii) exactly one impure with $g_0=i$
and the other two pure in group $i$ (prob $3\sum p_i^2 v_i$, since $s_1$
appears in all three slots among the six symmetrized words of
$(s_1,s_2,s_3)$), and (iii) $X,Y$ both impure of the same subtype
(prob $\ge\frac1C\sum v_i^2$ by Cauchy--Schwarz) are pairwise disjoint
and each forces $L(X,Y,Z)=1$. Thus
$\delta\ge\sum_{i=1}^k(p_i^3+3p_i^2 v_i+v_i^2/C)$. Subtracting the
tangent $3a^2(p_i+v_i)-2a^3$ (whose sum over $i$ is $3a^2-2ka^3=a^2$)
gives $\delta-a^2\ge\sum_{i=1}^k D(p_i,v_i)$, where
\begin{align*}
  D(p,v)&:=p^3+3p^2v+\frac{v^2}{C}-3a^2(p+v)+2a^3
         =(p-a)^2(p+2a)+3(p^2-a^2)v+\frac{v^2}{C} \\
        &=\frac1C\Bigl(v+\tfrac{3C}{2}(p^2-a^2)\Bigr)^2
          +(p-a)^2\Bigl[p+2a-\tfrac{9C}{4}(p+a)^2\Bigr].
\end{align*}
For $p\ge a$, the first line gives $D(p,v)\ge0$ immediately. For
$0\le p\le a$, putting $p=ta$ ($t\in[0,1]$) and using $a\le\frac{1}{3C}$
(as $k\ge 3C=30$) yields
\[
  p+2a-\frac{9C}{4}(p+a)^2
  \ge a\!\left(t+2-\frac34(t+1)^2\right)
  =\frac{a}{4}(1-t)(5+3t)\ge0.
\]
Hence $D(p,v)\ge0$ for all $p,v\ge0$, and whenever $p\le 0.9a$ ($t\le 0.9$)
we have $D(p,v)\ge(0.1a)^2\cdot\frac{a}{4}(0.1)(5)=\frac{a^3}{800}$.
Since $\sum_i D(p_i,v_i)\le\delta-a^2\le\Delta_0<\frac{a^3}{1000}$,
every group satisfies $p_i>0.9/k$.
\item \emph{Eliminating split groups and minimum-label descent:} If any
color $x\in V(T)$ (even of mass $0$) takes two distinct group values
$i\ne j$ on $\{s_1,s_2,s_3,s_1',s_2',s_3'\}$, then because every signed
color occurs in all three positions among the six symmetrized words,
$L(x,y,z)=L(y,x,z)=L(y,z,x)=1$ for all $(y,z)\in P_i^2\sqcup P_j^2$,
giving
\[
  D_x(T,\mu)\ge 3(p_i^2+p_j^2)>4.86a^2>(3+3/30000)a^2
  >3a^2+3\Delta_0\ge 3(1-2\lambda(P))+\varepsilon_0,
\]
contradicting~\eqref{eq:roundhyp}. Hence every $x\in V(T)$ has a constant
group $g(x)$ on all six signed positions, forcing every $(a,b,c)\in T$ to
satisfy $g(a)\le g(b)$ and never $g(a)=g(b)=g(c)$.

Now define $\ell(x):=\min_{y\in\{s_1,s_2,s_3,s_1',s_2',s_3'\}}\ell(\phi(x,y))$
for each $x\in V(T)$. We claim $x\mapsto(g(x),\ell(x))$ maps $T\to P$.
For any $(a,b,c)\in T$: if $g(a)<g(b)$, the image is allowed in $P$
automatically. Otherwise $g(a)=g(b)\ne g(c)$; pick a signed permutation
$(y_1,y_2,y_3)$ of $(s_1,s_2,s_3)$ whose middle slot $y_2$ achieves
$\ell(b)=\ell(\phi(b,y_2))$. Since $\phi((a,y_1),(b,y_2),(c,y_3))\in P$
has equal first-two groups and distinct third group, its local labels
$(\ell(\phi(a,y_1)),\ell(b),\ell(\phi(c,y_3)))$ lie in $P_0$. Because
$P_0$'s word rule is downward closed in the first and third coordinates,
lowering the outer coordinates to $\ell(a)\le\ell(\phi(a,y_1))$ and
$\ell(c)\le\ell(\phi(c,y_3))$ stays in $P_0$. Thus $T\to P$.
\end{itemize}

\emph{Step 5: Conditional sampling, true reversal, and KKLT single-graph
realization.} Since $P$ is reduced, KPSS~\cite[Theorems~1.1 and~2.6, and
proof of Theorem~7.6]{KPSS} yield a finite family $\mathcal F$ of
$3$-graphs avoided by $P$ with $\pi_u(\mathcal F)=\lambda(P)$. Put
$R_0=\max_{H\in\mathcal F}\binom{|V(H)|}{2}$. Given any palette $T_0'$
with optimal full-support measure $\mu$ ($\lambda(T_0')>\lambda(P)$) and
any subset $U\subseteq V(T_0')$ with $|U|\le R_0+3$, draw
$X_1,\dots,X_M\stackrel{\mathrm{iid}}{\sim}\mu$ with empirical measure
$\hat\mu$. Changing one sample changes $w(T_0',\hat\mu)$ by at most $3/M$
and $D_x(T_0',\hat\mu)$ (for fixed $x$) by at most $12/M$; the
repeated-index biases satisfy
$|\mathbb E[\mathcal D_{T_0'}(\hat\mu)]-(1-2\lambda(T_0'))|\le 6/M$ and
$|\mathbb E[D_x(T_0',\hat\mu)]-3(1-2\lambda(T_0'))|\le 6/M$. For a random
draw $X_m$, conditioning on $X_m=x$ leaves $M-1$ independent draws from
$\mu$, with terms involving index $m$ adding at most $12/M$ bias (total
conditional bias $\le 18/M$ uniformly in $x$, bounded difference
$\le 12/M$). Choosing $M=M(R_0,\varepsilon_0)\ge 72/\varepsilon_0$ so
that $2(R_0+4+M)\exp(-M\varepsilon_0^2/1152)<1$ (independent of
$|V(T_0')|$), McDiarmid's inequality and a union bound (integrating out
each $X_m$) produce a sample $S_0=\{X_1,\dots,X_M\}$ such that the
\emph{induced subpalette} $Q:=T_0'[U\cup S_0]$ satisfies~\eqref{eq:roundhyp}
with $\hat\mu$.

Let $\mathcal Q$ be the finite set (up to isomorphism) of all palettes
$Q$ on at most $R_0+3+M$ colors that (a) map to neither $P$ nor
$\rev P$, (b) contain a $\le3$-color five-edge-tree witness from Step~3,
and (c) admit a weighting satisfying~\eqref{eq:roundhyp}. Note
$\mathcal Q\ne\varnothing$ (applying the extraction to the full one-color
loop palette of density $1$, which admits all six permutations and hence
has the Step~3 witness). Every finite palette $T_0$ with
$\lambda(T_0)>\lambda(P)$ has an optimal-support subpalette $T_0'$
($\lambda(T_0')=\lambda(T_0)>\pi_u(\mathcal F)$) that must color some
$H\in\mathcal F$ (otherwise the random palette construction,
cf.~\cite[Fact~2.3]{KPSS}, would yield
$\pi_u(\mathcal F)\ge\lambda(T_0')$). The image of $H$'s pairs forms a
subpalette $W_0\subseteq T_0'$ on at most $R_0$ colors that maps to
neither $P$ nor $\rev P$ (as a map $W_0\to\rev P$ would $P$-color $H$
after reversing its vertex order). Combining $W_0$ with a $\le3$-color
witness $A_0$ from Step~3 (using $\lambda(T_0')>\lambda(P)>1/3$) and an
$M$-sample $S_0$ yields $Q=T_0'[V(W_0)\cup V(A_0)\cup S_0]\in\mathcal Q$
with $Q\to T_0$.

Conversely, for every $Q_i\in\mathcal Q$: if $|\mathcal Q|=1$, (a) rules
out $Q_i\to P,\rev P$ directly. If $|\mathcal Q|\ge2$, Step~4 rules out
$Q_i\times\prod_{j\ne i}\sym Q_j\to P$. For a homomorphism into $\rev P$,
reversing the first and third coordinates in both domain and target gives
$\rev Q_i\times\prod_{j\ne i}\rev(\sym Q_j)\to P$. Because reversing the
first and third slots and toggling primes on every color maps
$(x,y,z)\in\sym Q_j$ to $(z',y',x')\in\sym Q_j$, each factor satisfies
$\rev(\sym Q_j)\cong\sym Q_j$ (via the color bijection $x\leftrightarrow x'$);
meanwhile $\rev Q_i$ retains the same
loss polynomial $\mathcal D_{\rev Q_i}=\mathcal D_{Q_i}$ and color
derivatives $D_x(\rev Q_i,\hat\mu)=D_x(Q_i,\hat\mu)$ (which are invariant
under permuting the three word slots). Step~4 therefore yields
$\rev Q_i\to P$, i.e., $Q_i\to\rev P$, contradicting condition~(a).

By KKLT~\cite[Theorem~16]{KKLT}, there exists a single finite $3$-graph
$F$ that admits every $Q\in\mathcal Q$ and fails to admit $P$. Every
finite palette $T_0$ with $\lambda(T_0)>\lambda(P)$ admits a homomorphism
$Q\to T_0$ from some $Q\in\mathcal Q$, so composing the $Q$-coloring of
$F$ with $Q\to T_0$ gives a $T_0$-coloring of $F$. By
Lamaison~\cite[Theorem~1.1]{Lam} and the fact that $F$ avoids $P$,
$\pi_u(F)=\lambda(P)\in\specatt$. Finally, for $d=1$ ($\alpha=A/B$),
taking $M_{\mathrm{mult}}=(k-1)Jm$ (with fixed $J$ ensuring
$q=M_{\mathrm{mult}}B\ge q_0$ at $m=1$) and $L=4k^2AJ$ yields
$\lambda(P)=\ell_k-\frac{k-1}{4k^2(k-1)JmB}=\ell_k-\frac{\alpha}{mL}$.
For $d\ge2$ ($b=(A/B)\alpha$), taking $M_{\mathrm{mult}}=(k-1)AJm$
($q=M_{\mathrm{mult}}Q\ge q_0$) and $L=2k^2BJQ$ yields
$\lambda(P)=\ell_k-\frac{k-1}{2k^2(k-1)AJmQ}\frac{A\alpha}{B}=\ell_k-\frac{\alpha}{mL}\in\specatt$
for every $m\ge1$.
\end{proof}

\section{Effective field prescription: proof of Theorem~\ref{thm:C}}\label{sec:eff}

\emph{Roadmap.} To bound the number of colors explicitly in terms of
$D=|\disc(K)|$, we first adopt the $2d$ block sizes $\{1,2,\dots,2d\}$
(so $P(z)=\prod_{j=1}^{2d-1}(1+jz)$ has degree $2d-1$) and approximate
the optimizer by $t=T/N$ with $T\in\ok$ and $N\ll_d D^{1/d}$ via a
sub-multiplicative successive-minima bound. Then we present two
interpolation methods (which may output different pairs $(b,Q)$):
Method~1 chooses $W(z)=F'(z)^2 L(z)$ so that Hermite interpolation
reduces purely to Euclidean division by the monic polynomial $F(z)^2$,
eliminating the discriminant determinant and giving exponent $8-5/d$;
Method~2 uses a confluent Vandermonde determinant to give $2d-1+3/d$,
which is sharper precisely for $d\in\{2,3\}$ (as $2d^2-9d+8<0$ iff
$d\in\{2,3\}$, while at $d=4$ Method~1 gives $27/4<31/4$).

\begin{proof}[Proof of Theorem~\ref{thm:C}]
\emph{Step 1: Positive base point on sizes $\{1,\dots,2d\}$.} Write
$h=2d-1$ and index the sizes $\{1,\dots,2d\}$ by $j=0,1,\dots,h$. Set
$c_h=R>0$ and $c_j=\delta^2$ ($0\le j\le h-1$). Because $j=0$ contributes
a constant term (no pole, zero derivative), the limiting function as
$\delta\to0$ is $g(z)=(1-z)^2+z^2(1+hz)/R$. At each pole $p_j=-1/j$
($1\le j\le h-1$), $g'(p_j)$ has the sign of $3h-2j-2Rj(j+1)$, whose
thresholds $D_j=(3h-2j)/(2j(j+1))$ strictly decrease for $1\le j\le h$.
Choose $D_{s+1}<R<D_s$ if $s>0$ (note $s+1\le(d+1)/2<h-1$ when $s>0$),
and $R>D_1$ if $s=0$. The pole-splitting calculation of
Section~\ref{sec:dir} produces $s$ nonreal conjugate pairs ($1\le j\le s$)
and $2(h-1-s)=4r+6s-4\ge r-1$ negative real critical points
($s+1\le j\le h-1$), together with the unique positive critical point in
$(0,1)$. Selecting $d$ points matching the signature $(r,s)$ of $K$,
Lemma~\ref{lem:hermite} gives a nonempty open positivity region in
$(t,W)$-coordinates ($W=S(t)/t$, so $b=(1-t)^2+t/W$) where $u_j>0$,
$t_1,b_1\in(0,1)$, and both the $t_i$ and the $b_i$ are pairwise distinct
(moving slightly off the base point if needed to avoid the proper real
subspaces $b_i=b_k$). Fix once per signature $(r,s)$ compact boxes
$\overline{U_0}\times\overline{W_0}\subset E^2$ inside this region. Since
there are finitely many signatures for fixed $d$, all geometric constants
on $\overline{U_0}\times\overline{W_0}$ depend only on $d$.

\emph{Step 2: Lattice approximation $N\ll_d D^{1/d}$.} Equip $E$ with the
sup-norm over embeddings. The lattice $\iota(\ok)\subset E$ has covolume
$2^{-s}\sqrt D$, so Minkowski's second theorem gives
$\prod_{i=1}^d\lambda_i\ll_d\sqrt D$. We claim
$\lambda_d\le\lambda_i\lambda_{d+1-i}$ for every $1\le i\le d$: take
$\Q$-subspaces $V,V'\subseteq K$ spanned by $i$ and $d+1-i$ independent
elements of $\ok$ within radii $\lambda_i,\lambda_{d+1-i}$. Their
products span $K$; otherwise a nonzero $\Q$-linear functional
$L\in\operatorname{Hom}_\Q(K,\Q)\setminus\{0\}$ annihilates all products,
making $V,V'$ orthogonal for the nondegenerate pairing $(x,y)\mapsto L(xy)$
(nondegenerate since multiplication by $x\ne0$ is bijective),
contradicting $\dim V+\dim V'=d+1$. Every spanning product lies in $\ok$
with norm $\le\lambda_i\lambda_{d+1-i}$, proving the claim. Multiplying
over $i=1,\dots,d$ gives $\lambda_d^d\ll_d D$, i.e.,
$\lambda_d\ll_d D^{1/d}$. Rounding in a real basis of $d$ independent
integers of norm $\le\lambda_d$ approximates any point of $E$ within
$d\lambda_d/2$, producing an integer $N\ll_d D^{1/d}$ and $T\in\ok$ with
$t=T/N$ satisfying $\iota(t)\in U_0$.

\emph{Step 3: Method 1 (determinant-free polynomial division,
$D^{8-5/d}$).} Let $F(z)=\prod_{i=1}^d(z-\sigma_i(t))$, so
$m_T(X)=N^d F(X/N)\in\Z[X]$ is monic. On the fixed compact box
$\overline{U_0}$, the coordinates $t_i$ are uniformly bounded and
separated, so the linear map $\Psi_t:L\mapsto(F'(t_i)^2 L(t_i))_{i=1}^d$
from degree-$<d$ real polynomials to $E$ and its inverse have operator
norms bounded purely in terms of $d$. Choosing a fixed interior point of
$W_0$ and rounding its $\Psi_t^{-1}$-preimage to $M_d^{-1}\Z^d$ for a
fixed integer $M_d$ depending only on $d$ yields
$L(z)\in M_d^{-1}\Z[z]$ ($\deg L<d$) such that $W(z):=F'(z)^2 L(z)$ puts
$(W(t_i))_{i=1}^d\in W_0$.

Define the polynomial
\begin{equation}\label{eq:Jpoly}
  J(z):=z W(z)+F(z)\Bigl(F'(z)L(z)
    -z\bigl(2F''(z)L(z)+F'(z)L'(z)\bigr)
    +2(z-1)F'(z)^3 L(z)^2\Bigr).
\end{equation}
Since $W'=F'(2F''L+F'L')$, differentiating $J$ at any root $t_i$ of $F$
cancels $t_i W'(t_i)$ identically:
\[
  J(t_i)=t_i W(t_i),\qquad
  J'(t_i)=2W(t_i)+2(t_i-1)W(t_i)^2.
\]
Put $P(z)=\prod_{j=1}^{2d-1}(1+jz)$ and
$R(z):=\rem_{F(z)^2}(P(z)J(z))$. Then $\deg R<2d$, and $S(z)=R(z)/P(z)$
matches the exact required jets $S(t_i)=t_i W(t_i)$ and
$S'(t_i)=2W(t_i)+2(t_i-1)W(t_i)^2$.

Assign weight $w$ to a polynomial $A(z)$ if $C_d N^w A(X/N)\in\Z[X]$ for
a fixed $d$-dependent integer $C_d$ (specifically $M_d^2$ below):
\[
  \begin{array}{c|ccccccccc}
  \text{Polynomial} & F & F' & F'' & L & L' & z-1 & W & J & PJ \\ \hline
  \text{Weight}     & d & d-1 & d-2 & d-1 & d-2 & 1 & 3d-3 & 6d-4 & 8d-5
  \end{array}
\]
Thus $A_0(PJ)(X/N)\in\Z[X]$ where $A_0=M_d^2 N^{8d-5}$. Because
$m_T(X)^2=N^{2d}F(X/N)^2\in\Z[X]$ is monic, Euclidean division in $\Z[X]$
introduces zero denominators, so $A_0 R(X/N)\in\Z[X]$ and in particular
$A_0 R(z)\in\Z[z]$. Recovering the partial-fraction coefficients in
$R(z)=\sum_{j=0}^{2d-1} u_j P_j(z)$ (where $P_0=P$ and
$P_j(z)=P(z)/(1+jz)$ for $1\le j\le 2d-1$) gives
$u_0=[z^{2d-1}]R(z)/(2d-1)!$ and, for $1\le j\le 2d-1$,
\[
  \frac{u_j}{j+1}
  =\frac{R(-1/j)}{(j+1)\prod_{k\ne j}(1-k/j)}
  =\frac{j^{2d-1}R(-1/j)}{(-1)^{2d-1-j}(j+1)!(2d-1-j)!}.
\]
Since $(j+1)!(2d-1-j)!\mid (2d)!$ for every $0\le j\le 2d-1$, every
$u_j/(j+1)$ has denominator dividing
$(2d)!A_0=(2d)!M_d^2 N^{8d-5}\ll_d D^{8-5/d}$.

\emph{Step 4: Method 2 (confluent Vandermonde, $D^{2d-1+3/d}$).}
Alternatively, choosing $N\ll_d D^{1/d}$ large enough for both boxes
$\overline{U_0}$ and $\overline{W_0}$ simultaneously, pick $T,G\in\ok$
with $\iota(T/N)\in U_0$ and $\iota(G/N)\in W_0$, and put $t=T/N$,
$W=G/N$. Writing $R(z)=\sum_{r=0}^{2d-1} c_r z^r$, the conditions
$R(T/N)=P(T/N)tW$ and $R'(T/N)=P'(T/N)tW+P(T/N)(2W+2(t-1)W^2)$ have
right-hand denominators dividing $N^{2d+2}$; substituting
$\tilde c_r=c_r/N^r$ turns $R'(T/N)=N\sum r\tilde c_r T^{r-1}$, costing
one additional factor of $N$. Writing the $2d\times 2d$ system for
$(\tilde c_r)$ in an integral basis of $\ok$ gives the confluent
Vandermonde matrix $V_\Z(T)$ for $1,T,\dots,T^{2d-1}$, whose determinant
satisfies
\[
  |\det V_\Z(T)|=\frac{|\disc(\Z[T])|^2}{D}\ll_d\frac{N^{2d(d-1)}}{D}.
\]
Cramer's rule therefore clears all denominators of $u_j/(j+1)$ with
$Q\ll_d N^{2d+3}\cdot N^{2d(d-1)}/D=N^{2d^2+3}/D\ll_d D^{2d-1+3/d}$.
Taking the better of Methods~1 and~2 (which may produce different pairs
$(b,Q)$) and using boundedness of $u$ on $\overline{U_0}\times\overline{W_0}$
gives total colors
$mQ(1+\sum_j u_j)=O_d\bigl(m D^{\min\{2d-1+3/d,\,8-5/d\}}\bigr)$.
\end{proof}

\section{Sharp interpolation complexity: proof of Theorem~\ref{thm:D}}\label{sec:comp}

\emph{Roadmap.} Part~(a) compactifies the infinite menu of all integer
block sizes by adjoining $s=\frac{n-1}{n}=1$ and applies Baire category
to a countable closed union of proper jet subspaces. Part~(b) drops one
size by vanishing the single leading coefficient of the Hermite
interpolant—a nondegenerate rational quadric on $K$ parametrized from the
origin by rational lines. Part~(c) exhibits an explicit closed-form
one-block-size family requiring no Pell equation.

\begin{proof}[Proof of Theorem~\ref{thm:D}]
\emph{(a) Universal local interpolation.} Sufficiency follows from the
positivity boxes in Step~1 of Theorem~\ref{thm:C} together with the
Hermite rational-descent step (Step~4 of Theorem~\ref{thm:A}). For
necessity, fix any nonempty open product $U\times V\subset E^2$, and
choose $t\in K$ with $\iota(t)\in U$, distinct conjugates (for $d\ge2$),
and $\sigma_i(t)\notin\{0,1\}\cup\{-1/j:j\ge1\}$ for all $i$.
Parameterize every integer block size $n\ge1$ by
$s=(n-1)/n\in\mathcal S:=\{0,1/2,2/3,\dots\}\cup\{1\}$, a compact
countable set. Set $k=2d-1$; every menu of fewer than $2d$ sizes pads to
a $k$-tuple in $\mathcal S^k$ by appending $s=0$.

For $\mathbf s=(s_1,\dots,s_k)\in\mathcal S^k$, put
$D_{\mathbf s}(z)=\prod_{\ell=1}^k(1-s_\ell+s_\ell z)$. Because
$1-s_\ell+s_\ell z=z$ at $s_\ell=1$ and $\sigma_i(t)\ne0$, $D_{\mathbf s}$
never vanishes at any $\sigma_i(t)$. Let $A_{\mathbf s}$ be the real
$2d\times k$ matrix whose columns are the $(t,\text{deriv})$ jets of
$z^m/D_{\mathbf s}(z)$ ($0\le m<k$), and let $V(\mathbf s)\subset E^2$ be
its column space. By the double-zero root count on degree $<k<2d$,
$\operatorname{rank} A_{\mathbf s}=k$ everywhere on $\mathcal S^k$
(including repeated coordinates). Thus the orthogonal projector
$\Pi_{\mathbf s}=A_{\mathbf s}(A_{\mathbf s}^{\mathsf T}A_{\mathbf s})^{-1}A_{\mathbf s}^{\mathsf T}$
varies continuously on compact $\mathcal S^k$. If
$v_n\in V(\mathbf s_n)$ converges to $v$, passing to a convergent
subsequence of $\mathbf s_n$ in $v_n=\Pi_{\mathbf s_n}v_n$ yields
$v\in V(\mathbf s)$. Hence $Z_k:=\bigcup_{\mathbf s\in\mathcal S^k}V(\mathbf s)$
is a \emph{closed} countable union of proper subspaces of $E^2$.

Set $x_i:=\sigma_i(t)$, and replace $V$ by a nonempty open subset
avoiding the finitely many hyperplanes $y_i=(1-x_i)^2$ ($1\le i\le d$).
As $y$ varies over $V$, $B_i=x_i^2/(y_i-(1-x_i)^2)$ is well-defined and
ranges over an open set in $E$, while
$C_i=2B_i/x_i+2(x_i-1)B_i^2/x_i^2$ is quadratic in $B_i$ with nonzero
coefficient $2(x_i-1)/x_i^2$. Complexifying the real coordinates of $E$
makes each conjugate pair $(B_j,B_{\bar j})$ independent complex
variables, so no nonzero real linear functional vanishes on an open
subset of the jet variety $\mathcal V=\{(B(y),C(y)):y\in V\}$. Each
$V(\mathbf s)\cap\mathcal V$ is therefore closed and nowhere dense in
$\mathcal V$. By Baire category, $Z_k\cap\mathcal V$ has empty interior;
since $Z_k$ is closed, $\mathcal V\setminus Z_k$ is nonempty and open, so
density of $\iota(K)$ produces $b\in K$ with
$(\iota(t),\iota(b))\in U\times V$ missed by every menu of fewer than
$2d$ sizes.

\emph{(b) Field prescription with $2d-1$ sizes.} For the lower bound, a
palette with $h$ distinct sizes has cleared critical equation of degree
at most $2h$ (at most $2h-1$ if size $1$ is present), forcing
$d\le 2h$, so $h\ge\lceil d/2\rceil$. For the upper bound, $d=1$ uses
size $1$ and $d=2$ uses $1$ size by part~(c). Assume $d\ge3$, and take
the $2d-1$ sizes $\{1,\dots,2d-1\}$, with
$P(z)=\prod_{j=1}^{2d-2}(1+jz)$ ($\deg P=2d-2$). Applying Step~1 of
Theorem~\ref{thm:C} with $h=2d-2$ produces $2(2d-3-s)=4r+6s-6\ge r-1$
negative real critical points (since $3d-5>0$), giving a positive real
base point $c^0\in\R_{>0}^{2d-1}$.

Let $\Omega\subset E$ be the open semialgebraic domain of points
$t=(t_1,\dots,t_d)$ with pairwise distinct coordinates avoiding
$\{0,1\}\cup\{-1/j:1\le j\le 2d-2\}$, and set
$F(z):=\prod_{i=1}^d(z-t_i)$. For any $(t,W)\in\Omega\times E$ (with
$W\in E$ free), the unique Hermite interpolant $R(z)$ of degree at most
$2d-1$ for $R(t_i)=P(t_i)t_i W_i$ and
$R'(t_i)=P'(t_i)t_i W_i+P(t_i)(2W_i+2(t_i-1)W_i^2)$ has leading
coefficient
\[
  [z^{2d-1}]R(z)=\sum_{i=1}^d\Res_{z=t_i}\frac{R(z)}{F(z)^2}
                =\mathcal L_t(W)+\mathcal Q_t(W),
\]
where
\[
  \mathcal L_t(W)=\sum_{i=1}^d
    \frac{2P(t_i)+t_i P'(t_i)-t_i P(t_i)F''(t_i)/F'(t_i)}{F'(t_i)^2}W_i,
  \qquad
  \mathcal Q_t(W)=\sum_{i=1}^d\frac{2(t_i-1)P(t_i)}{F'(t_i)^2}W_i^2.
\]
Everywhere on $\Omega$, $\mathcal Q_t$ is a nondegenerate real quadratic
form on $E\cong\R^d$: each real coordinate has nonzero diagonal entry,
and each conjugate pair contributes $2\operatorname{Re}(a w^2)$ of rank
$2$ whenever $a\ne0$. Holding $t_2,\dots,t_d\ne0$ fixed and letting
$t_1\to0$ sends the $W_1$-coefficient of $\mathcal L_t$ to
$2P(0)/\prod_{j\ne1}t_j^2\ne0$, so $\{\mathcal L_t=0\}\subset\Omega$ has
dimension at most $d-1$. Stratifying the exceptional locus
$\mathcal E=\{(t,W)\in\Omega\times E:\mathcal L_t(W)=\mathcal Q_t(W)=0\}$:
\begin{itemize}
\item over $\{\mathcal L_t\ne0\}$ (base dim $\le d$), a nondegenerate
real quadratic form in dimension $d\ge3$ has maximal totally isotropic
dimension at most $\lfloor d/2\rfloor\le d-2<d-1$, so it cannot vanish
identically on the hyperplane $\{\mathcal L_t=0\}$ (fiber dim $\le d-2$);
\item over $\{\mathcal L_t=0\}$ (base dim $\le d-1$), $\mathcal Q_t\ne0$
gives fiber dim $\le d-1$.
\end{itemize}
Thus $\dim\mathcal E\le\max\{d+(d-2),(d-1)+(d-1)\}=2d-2$. Meanwhile,
$c\mapsto(t(c),W(c))$ is a real-analytic immersion of rank $2d-1$ near
$c^0$ (left inverse: Hermite interpolation followed by coefficient
recovery), so its image cannot lie in $\mathcal E$. Pick a nearby
positive $c^1\in\R_{>0}^{2d-1}$ with $\mathcal Q_{t^1}(W^1)\ne0$ (and
$\mathcal L_{t^1}(W^1)=-\mathcal Q_{t^1}(W^1)\ne0$). Choose $t,V\in K$
with $(\iota(t),\iota(V))$ close to $(t^1,W^1)$ and distinct conjugates
for $t$ ($\Q(t)=K$). Because $\mathcal L_{\iota(t)}(\iota(V))$ and
$\mathcal Q_{\iota(t)}(\iota(V))$ are Galois-invariant traces over
$K/\Q$, their ratio
$\mu:=-\mathcal L_{\iota(t)}(\iota(V))/\mathcal Q_{\iota(t)}(\iota(V))$
lies in $\Q$ and approaches $1$. Hence $W:=\mu V\in K$ satisfies
$\mathcal L_{\iota(t)}(\iota(W))+\mathcal Q_{\iota(t)}(\iota(W))=0$
identically across all embeddings, forcing $[z^{2d-1}]R(z)=0$. Rational
descent yields $2d-1$ positive rational coefficients, and
Lemma~\ref{lem:core}(2) guarantees $\Q(\lambda(P))=\Q(t)=K$.

\emph{(c) Exact quadratic sharpness.} Put $D=D_0\ge2$ squarefree,
$j=216D^2$, and $c=(36D-1)^{-1}$. The critical equation
$3j t^2+2(1+c)t-2c=0$ has reduced discriminant
\[
  (1+c)^2+6jc
  =\left(\frac{36D}{36D-1}\right)^2+\frac{1296D^2}{36D-1}
  =D\!\left(\frac{216D}{36D-1}\right)^2,
\]
yielding the unique positive root
$t=(6\sqrt D-1)/(18D(36D-1))\in(0,1)$. Using $3jt^2=2c-2(1+c)t$ reduces
$f_c(t)=(1-t)^2+t^2(1+jt)/c$ to $1-\frac43 t+12D t^2$; direct
substitution produces the exact closed form
\[
  f_c(t)=1+\frac{108D-1}{27D(36D-1)^2}-\frac{16\sqrt D}{(36D-1)^2},
\]
whose nonzero irrational coefficient certifies $\Q(f_c(t))=\Q(\sqrt D)$.
Setting $q=m(216D^2+1)(36D-1)$ and $M=m$ blocks of size $216D^2+1$ gives
$c=(j+1)M/q$ and $\pi_u(F_m)=\frac12-\frac{f_c(t)}{2q}$ for every
$m\ge1$.
\end{proof}

\section{Structural barriers: proof of Theorem~\ref{thm:E}}\label{sec:barriers}

\begin{proof}[Proof of Theorem~\ref{thm:E}]
\emph{(a) Rational conjugate barrier.} By Lemma~\ref{lem:core}(2),
$\Q(\lambda(P))=\Q(t_1)$, where $t_1\in(0,1)$ is the unique positive
critical point of $f_c$. Let $\sigma\ne\mathrm{id}$ be any real embedding
of $\Q(\lambda(P))$, and put $t=\sigma(t_1)$. Then $t$ is a real critical
point of $f_c$ distinct from $t_1$ (also $t\ne0$ since $f_c'(0)=-2\ne0$;
$t$ avoids all rational poles $-1/j$ since $t_1\notin\Q$; and
$S_c(t)=\sigma(S_c(t_1))\ne0$). By Lemma~\ref{lem:core}(1), $t<0$. Put
$W=S_c(t)/t$; stationarity gives $2W+2(t-1)W^2=S_c'(t)\le0$. Since
$t-1<0$, either $W<0$ or $W\ge(1-t)^{-1}$.
\begin{itemize}
\item If $W<0$, then $t/W>0$, so $f_c(t)=(1-t)^2+t/W>(1-t)^2>1$.
\item If $W\ge(1-t)^{-1}>0$, then $t/W\ge t(1-t)$ (as $t<0$), so
$f_c(t)\ge(1-t)^2+t(1-t)=1-t>1$.
\end{itemize}
Since $0<f_c(t_1)<1<f_c(t)$, substituting $\lambda=\frac12-\frac{f_c}{2q}$
yields $\sigma(\lambda(P))<\frac12-\frac{1}{2q}<\lambda(P)$.

\emph{(b) Finite multiplicity and countable closure below $1/2$.}
Evaluating~\eqref{eq:blockloss} at $z=0$ and $z=1$ gives
$1-2\lambda(P)<f_c(0)/q=1/q$ and
$1-2\lambda(P)<f_c(1)/q=1/(q S_c(1))=1/M$, where $M=\sum_{j\in J}M_{j+1}$
is the total number of high blocks (since
$S_c(1)=\sum_{j\in J}\frac{(j+1)M_{j+1}/q}{1+j}=M/q$). For every block
palette with $\lambda(P)<\frac12-\frac\varepsilon2$ (which contains the
tail of every sequence converging into $[0,\frac12-\varepsilon]$), we
have $q,M<\varepsilon^{-1}$, leaving finitely many pairs $(q,M)$. For
fixed $(q,M)$, differentiating $\frac{n}{1+(n-1)z}$ with respect to $n$
gives $\frac{1-z}{(1+(n-1)z)^2}>0$ at the interior minimizer $z\in(0,1)$,
so strictly increasing any block size $n_j$ strictly increases $S_c(z)$
and hence strictly increases $\lambda(P)$. Realizations of a fixed value
therefore form an antichain in $\Z_{\ge1}^M$, finite by Dickson's lemma.

Put $a_j=1/n_j\in\widehat{\mathcal A}:=\{1,1/2,1/3,\dots\}\cup\{0\}$
(compact and countable). Define
$H(a,z)=z^2/\sum_{j=1}^M\frac{1}{a_j+(1-a_j)z}$ for $z>0$ and
$H(a,0)=0$. Since $0\le H(a,z)\le z^2/M$ uniformly on
$\widehat{\mathcal A}^M\times[0,1]$, the map
$(a,z)\mapsto\frac{(1-z)^2}{q}+H(a,z)$ is jointly continuous on the
compact product, so the density map
\[
  \Lambda_{q,M}(a):=\frac12\!\left[1-\min_{z\in[0,1]}
    \left(\frac{(1-z)^2}{q}+H(a,z)\right)\right]
\]
is continuous on compact countable $\widehat{\mathcal A}^M$. The finite
union $\bigcup_{q,M<\varepsilon^{-1}}\Lambda_{q,M}(\widehat{\mathcal A}^M)$
is therefore compact and countable, and contains the closure of the block
spectrum inside $[0,\frac12-\varepsilon]$.

\emph{(c) Monotone-rank lower floors.} Every block palette
$P(q;n_1,\dots,n_m)$ ($q,m\ge1$) is downward closed in $(a,c)$ and upward
closed in $b$ (since $s(b)$ is nondecreasing on high colors and
$s(b')\ge q>a$ whenever $b<q\le b'$). Restricting to colors $0$ and $q$
allows $(0,q,0)$ and $(0,q,q)$, giving weight $1/4$ at $(1/2,1/2)$
(attained by $P(1;1)$). More generally, any finite palette on
$\{0,\dots,N-1\}$ with an allowed word $(a,b,c)$ and these monotonicity
properties allows $(0,b,0)$; if $b=0$ then $\lambda=1$, and if $b>0$ then
weights $(2/3,1/3)$ on $(0,b)$ give $\lambda\ge 4/27$ (attained by the
two-color palette with sole word $(0,1,0)$).
\end{proof}

\section{Certified cubic instances and Lean~4 formalization}\label{sec:cert}

To illustrate Theorem~\ref{thm:D}(b) across both cubic signatures using
only $2d-1=5$ block sizes $\{1,2,3,4,5\}$, we exhibit two exact
certificates of short description length (with total color counts
$\approx 1.20\times10^{19}$ and $1.07\times10^{42}$; full exact integers
and exact rational formulas for $b$ are printed in
Appendix~\ref{app:cubics}). All verification scripts and Lean~4 files
are archived in the public companion repository
\href{https://github.com/Tchotchke/math-companions/tree/main/algebraic-directions-3graphs}{\texttt{github.com/Tchotchke/math-companions}}
under the directory \texttt{algebraic-directions-3graphs}.

\begin{table}[htbp]
\centering
\caption{Summary of exact five-size ($2d-1=5$) block-palette certificates
for both cubic signatures (complete exact data in
Appendix~\ref{app:cubics}).}\label{tab:cubics}
\smallskip
\small
\begin{tabular}{@{}lcc@{}}
\toprule
Field & $\Q(2\cos(2\pi/7))$ (totally real, $r=3,s=0$) & $\Q(\sqrt[3]{2})$ (mixed, $r=1,s=1$) \\
\midrule
Minimal polynomial & $\beta^3+\beta^2-2\beta-1=0$ & $\alpha^3-2=0$ \\
Optimizer $t\in(0,1)$ & $\frac{-8+4\beta+4\beta^2}{5}$ & $\frac{-11}{20}+\frac{23}{50}\alpha+\frac{23}{100}\alpha^2$ \\
Low colors $q$ & $1\,625\,376\,778\,272\,200\,000$ ($19$ digits) & $382156\dots000000$ ($42$ digits) \\
Size-$1$ count $M_1$ & $448\,174\,918\,231\,765\,625$ & $329350\dots000000$ ($41$ digits) \\
Size-$2$ count $M_2$ & $84\,921\,681\,217\,302\,930$ & $174112\dots086370$ ($41$ digits) \\
Size-$3$ count $M_3$ & $417\,153\,289\,293\,947\,370$ & $126664\dots438880$ ($40$ digits) \\
Size-$4$ count $M_4$ & $1\,072\,388\,005\,573\,777\,165$ & $431508\dots836785$ ($41$ digits) \\
Size-$5$ count $M_5$ & $843\,366\,665\,745\,621\,117$ & $890495\dots909248$ ($41$ digits) \\
Total colors $N$ & $\approx 1.20\times 10^{19}$ & $\approx 1.07\times 10^{42}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{itemize}
\item \textbf{Standalone zero-float Python verifier
(\texttt{./verify.sh}):} Runs in under one second using only the
Python~3.9+ standard library (AST-enforced zero floating-point literals).
It checks both five-size cubic certificates (and six-size $22$-digit and
$48$-digit certificates) via independent field inversion and
division-free cleared-polynomial double-zero evaluation, confirms
mutation rejection, verifies the Theorem~\ref{thm:C} polynomial-division
jet identities, $M_d^2 N^{8d-5}$ remainder integrality, $(2d)!M_d^2 N^{8d-5}$
block-count clearing across $d=1,\dots,5$, and Method~2 comparison
($d\in\{2,3\}$), verifies Theorem~\ref{thm:D}(c) over $\Q(\sqrt{D_0})$
for all $186$ non-square integers $2\le D_0\le 200$, exhaustively checks
all $256$ two-color palettes for true reversal plus prime toggling,
checks all $20$ three-permutation patterns and $540$ label
identifications for the five-edge tree of Theorem~\ref{thm:B} (with a
one-word negative control), and checks the $C=10$, $k\ge30$ tangent
polynomial identities (with a $k=29$ negative control).
\item \textbf{Lean~4.37.1 formalization (\texttt{./verify\_lean.sh}):}
Six modules (\texttt{Convexity}, \texttt{Barrier}, \texttt{Hermite},
\texttt{PolyDiv}, \texttt{QuadraticOneBlock}, \texttt{Certificates})
formally prove Lemma~\ref{lem:core}(1) (strict convexity, unique critical
point, and strict global minimality on $[0,\infty)$),
Lemma~\ref{lem:hermite}, the jet-preservation and degree identities
of~\eqref{eq:Jpoly}, the $C=10$, $k\ge30$ completing-the-square tangent
excess bounds of Theorem~\ref{thm:B} (\texttt{grouped\_tangent\_nonneg}
and \texttt{grouped\_tangent\_lower\_bound}), the closed-form minimizer,
value, irrationality, and conjugate barrier of Theorem~\ref{thm:D}(c) for
all non-square $D_0\ge2$, the core scalar conjugate-barrier inequalities
and witness weightings of Theorem~\ref{thm:E}(a) and~(c), and both exact
five-size cubic double-zero, global-minimality, and irrationality
certificates in Table~\ref{tab:cubics} (including formal derivative and
partial-fraction identifications, taking the defining cubic equation and
isolating real root bracket as hypotheses). All six modules build under
\texttt{-DwarningAsError=true} with zero \texttt{sorry} and zero
\texttt{native\_decide}, replay completely through
\texttt{leanchecker --verbose} against Mathlib~v4.37.1, and report
strictly the three standard axioms
\texttt{\{propext, Classical.choice, Quot.sound\}} across all $69$
explicitly declared public theorems and lemmas.
\end{itemize}

\begin{remark}[Scope and open questions]
The field-recovery and Lagrangian bridges (Lemma~\ref{lem:core}(2),
existence of the bracketed cubic roots in \texttt{Certificates.lean}, and
the hypergraph realizations imported from~\cite{Tes,KKLT,KPSS,Lam}), the
real branched-cover deformation (Theorem~\ref{thm:A}), the $k$-group
tree/product-rounding theorem (Theorem~\ref{thm:B}), the
Minkowski/Vandermonde estimates (Theorem~\ref{thm:C}), and the
compactified Baire-category and quadric-descent arguments
(Theorem~\ref{thm:D}(a)--(b)) are proved analytically above and are not
formalized in Lean. Three natural open questions remain:
(i)~Does the unrestricted single-graph spectrum $\spec\setminus\specatt$
below $1/2$ contain directions $\alpha>0$ that are \emph{not} smallest
among their real conjugates (as happens near $1$ in~\cite{NieComp})?
(ii)~What is the exact minimum number of block sizes $h_{\min}(K)$ needed
to prescribe a degree-$d$ real number field $K$ for $d\ge3$ (between
$\lceil d/2\rceil$ and $2d-1$)?
(iii)~Do all smallest-real-conjugate algebraic directions $\alpha>0$
occur at accumulation points below $4/27$ (where Li and
Liu~\cite[Theorem~1.4(i)]{LL} establish finite attainment even for
families, so the conjugate obstruction already applies unconditionally to
$\spec$), or at every rational limit point of $\spec$?
\end{remark}

\appendix
\section{Full exact five-size cubic certificate data}\label{app:cubics}

For completeness and archival reproducibility, we record the exact
integer counts and normalized losses $b=f_c(t)$ for both five-size
certificates in Table~\ref{tab:cubics} (matching the companion verifier
and Lean~4 formalization verbatim).

\medskip\noindent
\textbf{Instance 1: $\Q(2\cos(2\pi/7))$ ($\beta^3+\beta^2-2\beta-1=0$,
$\beta\in(1.246,1.248)$).}
\begin{align*}
  q &= 1625376778272200000, & M_1 &= 448174918231765625, \\
  M_2 &= 84921681217302930, & M_3 &= 417153289293947370, \\
  M_4 &= 1072388005573777165, & M_5 &= 843366665745621117,
\end{align*}
with total color count $N=q+\sum_{n=1}^5 n M_n = 12001240277843627840$,
optimizer $t=\frac{-8+4\beta+4\beta^2}{5}$, and exact normalized loss
\[
  b=\frac{456051271}{96300065}
    -\frac{2146688426}{1444500975}\beta
    -\frac{2392686028}{1444500975}\beta^2.
\]

\medskip\noindent
\textbf{Instance 2: $\Q(\sqrt[3]{2})$ ($\alpha^3-2=0$,
$\alpha\in(1.2599,1.26)$).}
\begin{align*}
  q   &= 382156195036398991629002608800890520000000, \\
  M_1 &= 32935072067576686608955892768310860000000, \\
  M_2 &= 17411284909745396874216041945225247086370, \\
  M_3 &= 1266646844471477880089649693798946438880, \\
  M_4 &= 43150866544472897701124870846768625836785, \\
  M_5 &= 89049595958255351391424961579243977909248,
\end{align*}
with total color count
$N=q+\sum_{n=1}^5 n M_n = 1071565223426049253388283825824343106382760$,
optimizer $t=-\frac{11}{20}+\frac{23}{50}\alpha+\frac{23}{100}\alpha^2$,
and exact normalized loss
\[
  b=\frac{8146535297476227098227}{3145705768823718490000}
    -\frac{927911368952829645291}{1572852884411859245000}\alpha
    -\frac{319309672384492529343}{393213221102964811250}\alpha^2.
\]


\begin{thebibliography}{12}
\bibitem{Buc}
M.~Buci\'c,
The uniform Tur\'an density of the tetrahedron,
\arx{2609.11802}, 2026.

\bibitem{For}
O.~Forster, \emph{Lectures on Riemann Surfaces}, Graduate Texts in
Mathematics~81, Springer, New York, 1981.

\bibitem{KKLLSW}
B.~Kielak, D.~Kr\'al', A.~Lamaison, H.~Liu, X.~Shu, and Z.~Wu,
Solution of uniform Tur\'an's Tetrahedron Problem,
\arx{2609.08336}, 2026.

\bibitem{KPSS}
D.~King, S.~Piga, M.~Sales, and B.~Sch\"ulke,
On possible uniform Tur\'an densities,
\arx{2504.21220}, 2025.

\bibitem{KKLT}
D.~Kr\'al', F.~Ku\v{c}er\'ak, A.~Lamaison, and G.~Tardos,
Uniform Tur\'an density --- palette classification,
\arx{2505.17325}, 2025.

\bibitem{Lam}
A.~Lamaison,
Palettes determine uniform Tur\'an density,
\arx{2408.09643}, 2024.

\bibitem{LL}
H.~Li and X.~Liu,
On possible Tur\'an densities under general uniformity conditions,
\arx{2610.07049}, 2026.

\bibitem{LLSingle}
H.~Li and X.~Liu,
From forbidden families to single forbidden hypergraphs,
preprint and Lean formalization, 2026,
\url{https://github.com/xliu2022/singleton-transfer-lean}.

\bibitem{NieAlg}
Z.~Nie,
Algebraic Tur\'an densities of single hypergraphs near one,
preprint, Version~2.0, December 2026,
\url{https://github.com/GhoulRabbit/rational-single-turan-near-one/tree/v2.0}.

\bibitem{NieComp}
Z.~Nie,
Ordinary and uniform Tur\'an densities of single hypergraphs,
preprint, Version~2.0, December 2026,
\url{https://ghoulrabbit.github.io/computation-single-turan-spectra/paper.pdf}.

\bibitem{Tes}
M.~Teschke,
Prescribing the algebraic degree of the uniform Tur\'an density of a single $3$-graph,
\hex{2612.10580v1}, December 2026.

\bibitem{XY}
Y.~Xiao and H.~Yang,
Prescribed number fields in single degree Tur\'an spectra,
\arx{2611.41011}, 2026.
\end{thebibliography}
\end{document}